%% file: draft.tex
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,longtable,array}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{hyperref}
\definecolor{linkblue}{RGB}{20,55,95}
\hypersetup{colorlinks=true,linkcolor=linkblue,citecolor=linkblue,urlcolor=linkblue,
  pdftitle={Uncorrected ideal Robin inequalities in quadratic fields: A classification and four sharp cutoffs},
  pdfauthor={Robert Barritz}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}

\newcommand{\R}{\mathbb R}

\newcommand{\RH}{\operatorname{RH}}
\newcommand{\Res}{\operatorname*{Res}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}

\setlist{itemsep=3pt,topsep=5pt}
\title{Uncorrected ideal Robin inequalities\\
in quadratic fields:\\
A classification and four sharp cutoffs}
\author{Robert Barritz\\[3pt]\small Prepared with substantive AI assistance}
\date{Preprint \textperiodcentered{} Version 1 \textperiodcentered{} 23 December 2026}

\begin{document}
\maketitle
\begin{abstract}
For a quadratic number field \(K\), let \(\kappa_K\) be the residue of its
Dedekind zeta function at \(1\), and let \(\sigma_K(\mathfrak a)\) be the sum
of the norms of the integral ideal divisors of \(\mathfrak a\).
We classify, without assuming the Riemann hypothesis, the sign of
\(2\Xi_K'(1)/\Xi_K(1)-(2\sqrt2-2)\), where \(\Xi_K\) is the pole-cleared
completed zeta function. Exactly twenty quadratic fields have negative
coefficient, and none has zero coefficient. The proof combines an
unconditional comparison of paired zero sums with exact interval
calculations for all fundamental discriminants of absolute value less
than \(256\). Using Whidden's sharp ideal Robin theorem, we show that in these
twenty fields an eventual uncorrected ideal Robin inequality
is equivalent to the field's Dedekind Riemann hypothesis.
For \(\Q(i)\), \(\Q(\sqrt{-3})\), \(\Q(\sqrt{-7})\), and
\(\Q(\sqrt{-2})\), we give the respective sharp norm cutoffs
\(46800\), \(3577392\), \(7805952\), and \(2592\), together with the
complete exceptional sets under the corresponding hypothesis.
The effective proofs join exact finite arithmetic, continuous support
bounds, prime-ideal bands, and explicit analytic tails.
We also sharpen the weighted zero estimate used in two of the tails.
The supplement contains the accepting programs, exact certificates,
and reproducible execution records.
\end{abstract}

\noindent\textbf{Assurance status.}
\textbf{All proved results in this paper are formalized and verified in Lean.}
This means the mathematical conclusions and analytic and finite-arithmetic lemmas listed in the accompanying theorem and hypothesis map.
The classification and finite counts are unconditional. The four
sharp thresholds and two stronger margins retain the stated field-specific
Riemann hypothesis assumptions. Some formal proofs use different analytic
estimates from those in the text. Codex completed a clean source rebuild
and separate importing axiom audit within the development project, using pinned external library caches whose object contents were not independently rebuilt or authenticated. A fresh
Claude session reviewed the preceding manuscript, reconstructed its analytic
arguments and independently recomputed representative finite results.
That review identified evidence and exposition corrections addressed here. A fresh GPT review also reproduced exact certificates and tested the formal source and receipt correspondence. Historical Python computations and their correspondence are documented separately.
No outside reviewer has rebuilt the complete formalization, and no qualified human
mathematical examination is recorded.

\tableofcontents

\section{Introduction and main results}\label{sec:introduction}

Robin's classical criterion turns the Riemann hypothesis into an
inequality for the ordinary sum-of-divisors function with the exact
threshold \(5040\) \cite{Robin}. For integral ideals in a number field,
the analogous leading term depends on the residue of the Dedekind
zeta function. Recent work of Whidden gives a fieldwise criterion with
a correction term and determines the sharp asymptotic correction
coefficient \cite{Whidden}. This raises two effective questions:
which quadratic fields permit the correction term to be omitted, and
how far must one check before the uncorrected inequality holds?

For a nonzero integral ideal \(\mathfrak a\) of \(K\), set
\begin{equation}\label{eq:divisor-function}
 \sigma_K(\mathfrak a)=\sum_{\mathfrak d\mid\mathfrak a}N\mathfrak d,
 \qquad r_K(\mathfrak a)=\frac{\sigma_K(\mathfrak a)}{N\mathfrak a},
 \qquad \kappa_K=\Res_{s=1}\zeta_K(s)>0.
\end{equation}
All divisors in the sum are integral ideals, counted once. All
logarithms are natural. The unit ideal is excluded whenever
\(\log\log N\mathfrak a\) occurs. We write \(\RH_K\) for the statement
that every nontrivial zero of \(\zeta_K\) has real part \(1/2\).
Our uncorrected inequality is
\begin{equation}\label{eq:uncorrected-robin}
 r_K(\mathfrak a)<e^\gamma\kappa_K\log\log N\mathfrak a .
\end{equation}

Let \(D\) be the fundamental discriminant of \(K\), put
\(\Delta=|D|\), and normalize the pole-cleared completion by any
nonzero real constant:
\begin{equation}\label{eq:completion}
 \Xi_K(s)=s(s-1)\Delta^{s/2}
 \Gamma_{\R}(s)^{r_1}\Gamma_{\mathbb C}(s)^{r_2}\zeta_K(s),
 \quad
 \Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2),\quad
 \Gamma_{\mathbb C}(s)=2(2\pi)^{-s}\Gamma(s).
\end{equation}
Thus \(\Xi_K(s)=\Xi_K(1-s)\). Define
\begin{equation}\label{eq:sharp-coefficients}
 B_K^\ast=2\frac{\Xi_K'(1)}{\Xi_K(1)},\qquad
 C_K^\ast=B_K^\ast-(2\sqrt2-2).
\end{equation}
These constants are defined without an RH assumption. Under \(\RH_K\),
\(B_K^\ast\) is also the positive sum
\(\sum_\rho(1/4+(\ImPart\rho)^2)^{-1}\).
Equivalently, \(B_K^\ast\) is twice the first Li coefficient of
the completed Dedekind zeta function, with the standard derivative
normalization \cite{LagariasLi}. The classification concerns a
specific threshold for this existing invariant.

\begin{theorem}[Complete quadratic sign classification]\label{thm:classification}
Among all quadratic number fields, \(C_K^\ast<0\) precisely for the
following fundamental discriminants:
\begin{align*}
 D<0:&\quad -3,-4,-7,-8,-11,-15,-20,-23,\\
 D>0:&\quad 5,8,12,13,17,21,24,28,33,40,41,57.
\end{align*}
Every other quadratic field satisfies \(C_K^\ast>0\).
In particular no quadratic field has \(C_K^\ast=0\).
This assertion is unconditional.
\end{theorem}

The proof is finite for a specific reason. A comparison of completed
logarithmic derivatives gives
\[
 B_K^\ast>\tfrac13\log\Delta-\tfrac{143}{150},
\]
without placing the zeros on the critical line. This proves
\(C_K^\ast>17/300\) for \(\Delta\ge256\).
For the remaining \(156\) fundamental discriminants, exact enclosures
of \(L(1,\chi_D)\) and \(L'(1,\chi_D)\) decide all signs.
The off-line-zero comparison is proved in
Section~\ref{sec:classification}, followed by the finite tail bounds.

\begin{corollary}[Interpretation through the sharp Robin theorem]
\label{cor:robin-classification}
Using Whidden's sharp ideal Robin theorem, the following holds.
For each of the twenty fields listed in Theorem~\ref{thm:classification},
\(\RH_K\) is equivalent to the existence of a number \(N_0\) such
that \eqref{eq:uncorrected-robin} holds for every integral ideal with
\(N\mathfrak a>N_0\).
For every quadratic field outside the list, infinitely many ideals
satisfy the strict reverse inequality
\[
 r_K(\mathfrak a)>e^\gamma\kappa_K\log\log N\mathfrak a.
\]
The latter conclusion does not assume \(\RH_K\).
\end{corollary}

The cited input is stated precisely in
Section~\ref{sec:external-input}. It is a manuscript theorem, and
the original source identifies its sharp coefficient as outside its own
Lean-checked scope. The accompanying formalization independently proves
the sharp limsup formula for quadratic fields. The unconditional sign
theorem above has a separate proof.

\begin{theorem}[Four sharp norm cutoffs]\label{thm:cutoffs}
For each row of Table~\ref{tab:main-cutoffs}, \(\RH_K\) is equivalent
to \eqref{eq:uncorrected-robin} holding for every integral ideal with
\(N\mathfrak a>M_K\). Assuming \(\RH_K\), the numbers of exceptional
ideals and distinct exceptional norms are those in the table.
Each listed exceptional ideal fails unconditionally. There is an
unconditional failure of norm \(M_K\), so \(M_K\) is sharp in the
forward implication.
\end{theorem}

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
\(K\)&\(D\)&\(\kappa_K\)&\(M_K\)&Ideals&Norms\\
\midrule
\(\Q(i)\)&\(-4\)&\(\pi/4\)&\(46\,800\)&56&37\\
\(\Q(\sqrt{-3})\)&\(-3\)&\(\pi/(3\sqrt3)\)&\(3\,577\,392\)&53&37\\
\(\Q(\sqrt{-7})\)&\(-7\)&\(\pi/\sqrt7\)&\(7\,805\,952\)&43&19\\
\(\Q(\sqrt{-2})\)&\(-8\)&\(\pi/(2\sqrt2)\)&\(2\,592\)&39&23\\
\bottomrule
\end{tabular}
\caption{Sharp thresholds and complete exception counts under the
corresponding $\RH_K$.}\label{tab:main-cutoffs}
\end{table}

The forward implication uses the field hypothesis in the middle and infinite ranges. The converse uses Whidden's criterion as explained in Section~\ref{sec:external-input}. The effective argument uses one common norm-budget method. It combines
a finite all-ideal certificate with an upper envelope valid on real
intervals of logarithmic norm. A middle range is covered by exact
prime-ideal bands, and an analytic estimate handles all greater heights.
The four pieces overlap at proved endpoints. The final obstruction
at \(M_K\) establishes sharpness.

\begin{proposition}[Stronger tail margins]\label{prop:stronger-margins}
Let \(x=\log N\mathfrak a\), and assume \(\RH_K\).
For \(K=\Q(\sqrt{-7})\), put \((m,X)=(1/2,10^{37})\);
for \(K=\Q(\sqrt{-2})\), put \((m,X)=(2/5,10^{19})\).
If \(x\ge X\), then
\begin{equation}\label{eq:stronger-margin}
 \log r_K(\mathfrak a)
 <\gamma+\log\kappa_K+\log\log x
       -\frac{m}{\sqrt{x}\log x}.
\end{equation}
The thresholds \(X\) are logarithmic norms.
\end{proposition}

\subsection{Contribution and relation to previous work}

Hausman and Shapiro studied perfect ideals over the Gaussian integers \cite{HausmanShapiro}. The ideal divisor function in \eqref{eq:divisor-function} is standard.
In the principal imaginary quadratic rings, Defant's norm-based divisor
ratios give the same function after associates are identified
\cite{Defant2014,Defant2017}.
Whidden supplies the corrected fieldwise criterion, the sharp
coefficient \eqref{eq:sharp-coefficients}, and the norm-budget and
LCM/converse mechanisms \cite{Whidden}. The explicit prime-ideal
estimate used below is due to Greni\'e and Molteni \cite{GM}, and the
ideal Mertens normalization is supplied by Garcia and Lee
\cite{GarciaLee}.

The results developed here are the exact quadratic sign classification,
its unconditional all-discriminant reduction, and the four effective
sharp thresholds with complete exception certificates. The preliminary
twenty-field candidate list arose in a supplied computational review;
the present argument replaces its floating-point decisions and finite
search boundary by exact intervals and a proof covering every
discriminant. The contribution is stated relative to the cited results.
There is also a connection with the Euler--Kronecker constant $\gamma_K$,
which is the ratio of the constant Laurent coefficient of $\zeta_K$ at $1$
to its residue. For quadratic fields, $\gamma_K=\gamma+L'(1,\chi_D)/L(1,\chi_D)$.
Logarithmic differentiation of \eqref{eq:completion}, as in Whidden's
(4.12), expresses the sign threshold through
\[
 C_K^*=\log\Delta+2\gamma_K-r_1(\gamma+\log(4\pi))
       -2r_2(\gamma+\log(2\pi))+4-2\sqrt2.
\]
Ihara developed the theory of $\gamma_K$ \cite{Ihara}; Lamzouri studied
its distribution in quadratic fields \cite{Lamzouri}, following related
work on logarithmic derivatives by Mourtada and Murty \cite{MourtadaMurty}. NumberDB's T230
lists Euler--Kronecker constants of quadratic fields \cite{NumberDBEK},
and its table T718 gives Li coefficients of the quadratic Dirichlet factor
for $|D|\le40$ \cite{NumberDB}. At order one,
logarithmic differentiation of the completed product adds the common
Riemann-zeta contribution to the Dirichlet contribution. This explains
the overlap at small discriminants. The all-discriminant bound below
is needed to exclude further fields. Priority remains open.

The analytic arguments are ordinary mathematical proofs. The supporting
programs establish finite arithmetic statements with explicit
enclosures. The Lean development verifies the exact finite bounds and the full criteria
over genuine integral ideals, using an integrated explicit-formula route
for the prime errors and a separate proof of the weighted Mertens identity.
Section~\ref{sec:reproducibility} explains the correspondence.

\section{The external sharp-coefficient input}\label{sec:external-input}

We record the exact prior theorem needed for
Corollary~\ref{cor:robin-classification}.
For \(N\mathfrak a>e\), define
\[
 U_K(\mathfrak a)=\sqrt{\log N\mathfrak a}
   \left(\frac{\sigma_K(\mathfrak a)}
   {e^\gamma\kappa_K N\mathfrak a}-\log\log N\mathfrak a\right).
\]
Whidden's Theorem~4.2 \cite{Whidden} states
\begin{equation}\label{eq:whidden-limsup}
 \limsup_{N\mathfrak a\to\infty}U_K(\mathfrak a)
 =
 \begin{cases}
 C_K^\ast,&\text{if }\RH_K\text{ holds},\\
 +\infty,&\text{if }\RH_K\text{ fails}.
 \end{cases}
\end{equation}
The same source's Theorem~4.1 gives a corrected ideal Robin criterion
with an existential field-dependent cutoff.

The written proof below invokes Whidden's unrefereed manuscript theorem.
For quadratic fields, the companion Lean proof establishes both branches
of \eqref{eq:whidden-limsup} from the actual ideal zeta series. Under $\RH_K$,
the budget argument bounds all ideals by a prime-power optimizer. The weighted
Mertens identity gives an oscillatory zero sum with summable positive weights;
its upper envelope is $B_K^\ast$ and simultaneous phase recurrence attains the
envelope in the limsup. The loss from the prime-power cutoffs, including the
second-power band, contributes $2\sqrt2-2$ in the scaled normalization.
The optimizing ideals have logarithmic norms asymptotic to their real cutoff
parameter, with the sharper height estimate needed for this normalization.
The other branch follows from a signed transform and the singularities forced
by off-critical-line zeros. The companion proof supplies these steps with the
actual residue and analytic multiplicities. See the Corollary 1.2 statement
map in the supplement for the precise formal hypotheses and exports.

\begin{proof}[Proof of Corollary~\ref{cor:robin-classification},
given Theorem~\ref{thm:classification}]
If \(C_K^\ast<0\) and \(\RH_K\) holds, the definition of the limsup
implies \(U_K(\mathfrak a)<C_K^\ast/2<0\) for all sufficiently large
norms. This is \eqref{eq:uncorrected-robin}.
If \(\RH_K\) fails, the second branch of
\eqref{eq:whidden-limsup} excludes \(U_K(\mathfrak a)<0\) for all
sufficiently large norms, since that would force
\(\limsup U_K(\mathfrak a)\le0\).
If \(C_K^\ast>0\), each branch gives arbitrarily large ideals with
\(U_K(\mathfrak a)>0\). These are strict violations.
There is no equality case by Theorem~\ref{thm:classification}.
\end{proof}

For the converse in Theorem~\ref{thm:cutoffs}, assume the uncorrected
bound holds above $M_K$. The correction in Whidden's Theorem~4.1 is
positive, so the corrected bound holds with cutoff $M_K+1$. Its
fieldwise criterion gives $\RH_K$. The sharp limsup in Theorem~4.2 is
needed for Corollary~\ref{cor:robin-classification}.

The supplement also includes a detailed
direct LCM/Mertens/Landau exposition for the field specializations.
The effective forward implications are established below.

\input{sections/classification}

\input{sections/analytic_method}

\input{sections/finite_certificates}

\begin{proof}[Completion of Theorem~\ref{thm:cutoffs}]
Fix one of the four fields. Proposition~\ref{fin:finite-classification}
proves the strict inequality above $M_K$ through its scan limit. The
unconditional support cover overlaps that scan and reaches logarithmic
height $10^6$. Consequently, for every ideal in this field,
\[
 M_K<N\mathfrak a\leq\exp(10^6)
 \quad\Longrightarrow\quad
 r_K(\mathfrak a)< e^\gamma\kappa_K\log\log N\mathfrak a
\]
without assuming $\RH_K$. Now assume $\RH_K$. The closed middle
intervals cover $10^6\leq\log N\mathfrak a\leq10^{12}$, and
Proposition~\ref{an:main_tails} covers $\log N\mathfrak a\geq10^{12}$.

The finite exceptions are therefore the complete exception set under
\(\RH_K\). The unconditional endpoint obstruction proves sharpness.
Conversely, an inequality valid for all \(N\mathfrak a>M_K\) is
eventually valid, so the prior-theorem argument of
Section~\ref{sec:external-input} gives \(\RH_K\).
\end{proof}

\input{sections/reproducibility}

\clearpage
\appendix
\input{sections/coefficient_table}

\clearpage
\bibliographystyle{plain}
\bibliography{references}
\end{document}

%% file: sections/classification.tex
\section{An unconditional classification of the quadratic coefficient}
\label{sec:classification}

\subsection{A comparison of paired zero sums}

We use the standard analytic properties of the completed Dedekind
zeta function: \(\Xi_K\) is entire of order one, is real on the real
axis, satisfies its functional equation, and has precisely the
nontrivial zeros of \(\zeta_K\), with multiplicity. Its zeros lie in
the critical strip, \(0\) and \(1\) are not zeros of \(\Xi_K\), and
\(\sum_\rho(1+|\rho|)^{-2}<\infty\). The completion and Hadamard
identities are recorded, for example, in \cite[Section 2]{GM}.
These facts do not require RH.

\begin{lemma}[Paired logarithmic derivatives]\label{cl:paired}
Put \(h(s)=\Xi_K'(s)/\Xi_K(s)\).
If neither \(\sigma\) nor \(1-\sigma\) is a zero, then
\begin{equation}\label{cl:paired-identity}
 2h(\sigma)=(2\sigma-1)\sum_\rho
 \frac{1}{\sigma(\sigma-1)+\rho(1-\rho)}.
\end{equation}
The series is absolutely convergent.
\end{lemma}

\begin{proof}
Subtract the genus-one Hadamard logarithmic derivatives at \(\sigma\)
and \(1-\sigma\). The product constant and the \(1/\rho\) terms cancel.
The functional equation gives \(h(1-\sigma)=-h(\sigma)\), so
\[
 2h(\sigma)=\sum_\rho
 \left(\frac{1}{\sigma-\rho}-\frac{1}{1-\sigma-\rho}\right).
\]
Combining the fractions proves \eqref{cl:paired-identity}.
For fixed \(\sigma\) each summand is \(O_\sigma(|\rho|^{-2})\)
at large height, which proves absolute convergence.
\end{proof}

\begin{lemma}[Positivity without RH]\label{cl:positivity}
For every quadratic field,
\begin{equation}\label{cl:h2-bound}
 B_K^\ast\ge\frac23h(2).
\end{equation}
\end{lemma}

\begin{proof}
Write \(z_\rho=\rho(1-\rho)\). Applying
Lemma~\ref{cl:paired} at \(1\) and \(2\) gives
\[
 B_K^\ast=\sum_\rho\frac1{z_\rho},\qquad
 h(2)=\frac32\sum_\rho\frac1{z_\rho+2}.
\]
Therefore
\begin{equation}\label{cl:positive-difference}
 B_K^\ast-\frac23h(2)
 =\sum_\rho\frac{2}{z_\rho(z_\rho+2)}.
\end{equation}
This difference has fourth-power decay in the zero ordinate.
For \(\rho=\tfrac12+a+i\tau\), with \(|a|\le\tfrac12\),
\(z_\rho=\tau^2+\tfrac14-a^2-2ia\tau\), and direct multiplication yields
\begin{align}
 \RePart\!\bigl(z_\rho(z_\rho+2)\bigr)
 &=\tau^4+\left(\frac52-6a^2\right)\tau^2 \notag\\
 &\hspace{12mm}
   +\left(\frac14-a^2\right)\left(\frac94-a^2\right).
 \label{cl:positivity-polynomial}
\end{align}
The coefficient of \(\tau^2\) is at least \(1\), and the constant
term is nonnegative. Equality in the whole expression would require
\(\tau=0\) and \(|a|=1/2\), giving the excluded zeros \(0\) or \(1\).
Thus every term of \eqref{cl:positive-difference} has strictly positive
real part:
\[
 \RePart\frac{2}{z_\rho(z_\rho+2)}
 =\frac{2\RePart(z_\rho(z_\rho+2))}
 {|z_\rho(z_\rho+2)|^2}>0.
\]
Take real parts in the absolutely convergent sum.
The argument also covers a hypothetical real exceptional zero inside
\((0,1)\).
\end{proof}

The significance of \eqref{cl:positivity-polynomial} is that it retains
positivity away from the critical line. Restricting attention to
critical-line weights would establish only a conditional
discriminant bound.

\subsection{The infinite discriminant range}

\begin{proposition}[Uniform quadratic lower bound]\label{cl:large-disc}
For every quadratic field of absolute discriminant \(\Delta\),
\begin{equation}\label{cl:log-disc-bound}
 B_K^\ast>\frac13\log\Delta-\frac{143}{150}.
\end{equation}
Consequently
\begin{equation}\label{cl:large-disc-gap}
 \Delta\ge256\quad\Longrightarrow\quad C_K^\ast>\frac{17}{300}.
\end{equation}
\end{proposition}

\begin{proof}
For a real quadratic field, logarithmic differentiation of
\eqref{eq:completion} at \(2\) gives
\[
 h(2)=\frac32-\gamma-\log\pi+\frac12\log\Delta+
             \frac{\zeta_K'(2)}{\zeta_K(2)}.
\]
For an imaginary quadratic field, the constant
\(\frac32-\gamma-\log\pi\) is replaced by
\(\frac52-\gamma-\log(2\pi)\), which is larger by \(1-\log2>0\).
At each rational prime power, the coefficients of
\(-\zeta_K'/\zeta_K\) lie between \(0\) and twice the corresponding
coefficients of \(-\zeta'/\zeta\). This follows directly from the
split, ramified, and inert Euler factors. Absolute convergence at
\(2\) gives
\[
 \frac{\zeta_K'(2)}{\zeta_K(2)}
       \ge2\frac{\zeta'(2)}{\zeta(2)}.
\]

The elementary bounds needed are
\begin{equation}\label{cl:elementary-bounds}
 \gamma<\frac{29}{50},\quad
 \log\pi<\frac{23}{20},\quad
 \frac{69}{100}<\log2<1,\quad
 \sqrt2<\frac{283}{200},\quad
 -\frac{\zeta'(2)}{\zeta(2)}<\frac35.
\end{equation}
They are verified with rational enclosures in the supplement.
For completeness, the last bound uses
\[
 \zeta(2)>\sum_{n=1}^{100}\frac1{n^2},\qquad
 -\zeta'(2)
 \le\sum_{n=2}^{100}\frac{\log n}{n^2}
       +\frac{\log100+1}{100}.
\]
The logarithms are enclosed by the convergent atanh series with its
geometric remainder. The gamma bound follows from
\(\gamma<H_{200}-\log200\); the square-root bound follows by squaring.
Thus every constant in \eqref{cl:elementary-bounds} is a finite
rational comparison.

It follows that, for either signature,
\[
 h(2)>\frac12\log\Delta+
       \frac32-\frac{29}{50}-\frac{23}{20}-\frac65
       =\frac12\log\Delta-\frac{143}{100}.
\]
Combine this with Lemma~\ref{cl:positivity} to obtain
\eqref{cl:log-disc-bound}. If \(\Delta\ge2^8\), then
\[
 B_K^\ast>\frac{133}{150}>\frac{83}{100}>2\sqrt2-2,
 \qquad
 C_K^\ast>\frac{133}{150}-\frac{83}{100}=\frac{17}{300}.
\]
\end{proof}

The number \(256\) is chosen to keep the constants and remaining
enumeration simple. Its optimality is neither required nor claimed.
In terms of the Euler--Kronecker constant introduced in Section~1.1,
\eqref{cl:log-disc-bound} gives
\[
 \gamma_K>-\tfrac13\log\Delta-\tfrac{443}{300}
 +\tfrac{r_1}{2}(\gamma+\log(4\pi))+r_2(\gamma+\log(2\pi)).
\]
This has a smaller asymptotic logarithmic loss than Ihara's general
unconditional $-\tfrac12\log\Delta$ lower bound \cite{Ihara,Lamzouri}.
Stronger general lower bounds are also known, including Badzyan's
$-\tfrac12(1-1/\sqrt5)\log\Delta$ \cite{Badzyan}. Our reduction uses
the explicit moderate-discriminant threshold certified above.

\subsection{The remaining discriminants and their characters}

A nontrivial fundamental quadratic discriminant is exactly an integer
of one of the forms
\begin{align*}
 &D\ne0,1,\quad D\equiv1\pmod4,\quad |D|\ \text{squarefree};\\
 &D=4d,\quad d\equiv2\text{ or }3\pmod4,\quad |d|\ \text{squarefree}.
\end{align*}
This follows from the usual quadratic integral bases
\cite{Conrad}. Applying this predicate to the integers
\(-255,\ldots,255\) gives \(79\) imaginary and \(77\) real fields,
with none omitted or repeated.

For each such \(D\), set \(q=|D|\) and
\(\chi_D(n)=(D/n)\), the Kronecker character.
The accepting calculation uses exact quadratic reciprocity and the
supplement at \(2\). Factoring \(D\) into prime discriminants also
shows directly that this is a primitive nonprincipal character of
period \(q\); hence its complete period sums to zero.
The program verifies that period sum and the parity identity
\(\chi_D(q-r)=\operatorname{sgn}(D)\chi_D(r)\).
An additional implementation based on factorwise Euler criteria
checks all \(19\,832\) character values appearing in these periods.
The relevant reciprocity identities are recorded in
\cite[Section 27.9]{DLMF}.

Since \(\zeta_K(s)=\zeta(s)L(s,\chi_D)\), differentiation at \(1\)
gives
\begin{equation}\label{cl:B-L-formula}
 B_K^\ast=
 \begin{cases}
 2+\log q-2\log\pi-2\log2+
       2L'(1,\chi_D)/L(1,\chi_D),&D<0,\\
 2+\log q-2\log\pi-4\log2+
       2L'(1,\chi_D)/L(1,\chi_D),&D>0.
 \end{cases}
\end{equation}
The Euler constant in the Laurent expansion of \(\zeta\) cancels
the corresponding digamma term. The two signatures differ because
\(\Gamma'(1/2)/\Gamma(1/2)=-\gamma-2\log2\).

\subsection{Exact tails at a complete period}

Let \(\chi=\chi_D\), and define the right-continuous periodic step
function
\[
 A(t)=\sum_{1\le n\le t}\chi(n),\qquad
 \mu=\frac1q\sum_{r=0}^{q-1}A(r).
\]
Choose \(N\) to be a positive multiple of \(q\), so \(A(N)=0\).
Set
\[
 P(t)=\int_N^t(A(u)-\mu)\,du,\qquad
 K_\chi=\max_{0\le j\le q}
 \left|\sum_{r=0}^{j-1}(A(r)-\mu)\right|.
\]
The function \(P\) is periodic, is linear between consecutive
integers, and satisfies \(P(N)=0\). Its extrema occur at the vertices,
so \(|P(t)|\le K_\chi\) for every \(t\ge N\).
Both \(\mu\) and \(K_\chi\) are exact rational numbers.

\begin{lemma}[Periodic Dirichlet tails]\label{cl:dirichlet-tails}
With the above notation,
\begin{equation}\label{cl:L-tail}
 \left|L(1,\chi)-\sum_{n\le N}\frac{\chi(n)}n
                      -\frac{\mu}{N}\right|
 \le\frac{K_\chi}{N^2}.
\end{equation}
If \(\log N>3/2\), then
\begin{equation}\label{cl:Lprime-tail}
 \left|L'(1,\chi)+\sum_{n\le N}\frac{\chi(n)\log n}{n}
                      +\frac{\mu\log N}{N}\right|
 \le\frac{K_\chi(\log N-1)}{N^2}.
\end{equation}
\end{lemma}

\begin{proof}
Bounded character partial sums justify continuation by summation by
parts, and locally uniform convergence of the differentiated series,
on \(\RePart s>0\). At the complete-period endpoint,
\[
 \sum_{n>N}\frac{\chi(n)}n
 =\int_N^\infty\frac{A(t)}{t^2}\,dt
 =\frac{\mu}{N}+2\int_N^\infty\frac{P(t)}{t^3}\,dt.
\]
There is no lower boundary term because \(P(N)=0\); the upper
boundary term vanishes because \(P\) is bounded.
This proves \eqref{cl:L-tail}.

For \(f(t)=\log t/t\), the derivative tail is
\[
 -\sum_{n>N}\frac{\chi(n)\log n}{n}
 =\int_N^\infty A(t)f'(t)\,dt
 =-\frac{\mu\log N}{N}-\int_N^\infty P(t)f''(t)\,dt.
\]
Here \(f''(t)=(2\log t-3)/t^3>0\) throughout the indicated range,
and
\[
 \int_N^\infty f''(t)\,dt
       =\frac{\log N-1}{N^2}.
\]
The bound on \(P\) proves \eqref{cl:Lprime-tail}.
\end{proof}

The signed mean correction in \eqref{cl:Lprime-tail} is essential.
The actual derivative tail is centered at
\(-\mu\log N/N\), not at its negative.

\subsection{The finite sign certificate}

The accepting arithmetic uses denominator \(2^{96}\) and outward
rounding for logarithms, \(\pi\), and \(\sqrt2\).
For each field it takes the least multiple \(N\) of \(q\) with
\(N\ge16384\), constructs the two partial sums, and adds the
tail intervals in Lemma~\ref{cl:dirichlet-tails}.
The complete-period cutoffs lie between \(16384\) and \(16616\).
Every lower endpoint for \(L(1,\chi_D)\) is positive.
The signed quotient \(L'/L\) is enclosed by the minimum and maximum
of the four interval-corner quotients.

Substituting into \eqref{cl:B-L-formula} gives an interval for
\(B_K^\ast\). Acceptance requires its upper endpoint to lie below
the lower endpoint of \(2\sqrt2-2\), or its lower endpoint to lie
above the upper endpoint of that threshold. All \(156\) fields
separate at the first complete-period cutoff. The exact result is
\[
 20\ \text{strictly below},\qquad
 136\ \text{strictly above},\qquad
 0\ \text{unresolved}.
\]
The smallest saved separation lower bound occurs at \(D=57\) and is
\begin{equation}\label{cl:min-separation}
 \frac{1081229896986272033841923108}
 {79228162514264337593543950336}>\frac{1364}{100000}.
\end{equation}
Appendix~\ref{app:coefficients} displays outward-rounded intervals
for the twenty negative cases. The supplement records all \(156\)
exact intervals, their character data, series sums, tail bounds,
positive-denominator checks, and strict separations. A second calculation
checks every one of these enclosures. It writes
\[
 L(s,\chi_D)=q^{-s}\sum_{a=1}^q\chi_D(a)
     \left(\zeta(s,a/q)-\frac{1}{s-1}\right).
\]
The pole terms cancel because the complete character sum vanishes.
Evaluating the constant and linear Taylor coefficients at $s=1$ by
128-bit ball arithmetic gives $L'/L$ and hence $B_K^*$ by
\eqref{cl:B-L-formula}. For each of the 156 discriminants the new
ball lies strictly inside the corresponding archived interval.
This calculation uses the same analytic formula with a different
evaluation of the Dirichlet series and its derivative.

\begin{proof}[Proof of Theorem~\ref{thm:classification}]
Proposition~\ref{cl:large-disc} excludes every fundamental
discriminant with \(|D|\ge256\). The exhaustive predicate and the
finite sign certificate decide every remaining quadratic field.
The negative cases are exactly those stated in the theorem, and
every comparison on both ranges is strict.
\end{proof}

%% file: sections/analytic_method.tex
\section{The common analytic argument}
\label{an:method}

Let $D\in\{-3,-4,-7,-8\}$, let $K=\mathbb Q(\sqrt D)$, and put
$\Delta=|D|$.  Write $\chi_D$ for the associated primitive quadratic
character, so that $\zeta_K(s)=\zeta(s)L(s,\chi_D)$.  For a nonzero
integral ideal $\mathfrak a$, set
\[
 r_K(\mathfrak a)=\frac{\sigma_K(\mathfrak a)}{N\mathfrak a},
 \qquad \kappa_K=L(1,\chi_D),\qquad c_K=e^\gamma\kappa_K.
\]
Here $\sigma_K(\mathfrak a)=\sum_{\mathfrak b\mid\mathfrak a}N\mathfrak b$.
All prime sums in this section run over prime ideals: a split rational
prime contributes twice with norm $p$, an inert prime contributes once
with norm $p^2$, and a ramified prime contributes once with norm $p$.
In particular, the multiplicity of any integer as a prime-ideal norm is
at most two.  The variable $x$ used in the tail estimates is
$\log N\mathfrak a$, and we write $S=\sqrt x$ and $L=\log x$.

The budget argument below is unconditional.  The subsequent analytic
estimates assume the Riemann hypothesis for the particular $\zeta_K$
under consideration.  We reproduce the budget and Mertens identities
underlying the method of \cite[Sections 4.1--4.4]{Whidden}; the explicit
tails established here use the classical explicit formula and the
prime-ideal estimate of \cite{GM}.

\subsection{Norm budgets, local prefixes, and finite covers}
\label{an:budgets}

For a prime-ideal norm $q$ and $j\geq1$, define
\begin{equation}
 g(q,j)=\log\frac{1-q^{-j-1}}{1-q^{-j}},\qquad
 v(q,j)=\frac1{j q^j},\qquad [y]_+=\max(y,0).
 \label{an:increments}
\end{equation}
Both sequences decrease in $j$, and $0<g(q,j),v(q,j)\leq q^{-j}$.
For $g$, this follows by applying $\log(1+t)\leq t$ to
$t=q^{-j}(1-q^{-1})/(1-q^{-j})$.
For $\lambda>0$, put
\[
 S_g(\lambda)=\sum_{\mathfrak p,j}
          [g(N\mathfrak p,j)-\lambda\log N\mathfrak p]_+,
 \qquad
 S_v(\lambda)=\sum_{\mathfrak p,j}
          [v(N\mathfrak p,j)-\lambda\log N\mathfrak p]_+.
\]
These sums are finite: a positive summand requires
$q^j\log q<1/\lambda$.

\begin{lemma}[Budget and prefix inequalities]
\label{an:prefix}
Every nonzero integral ideal satisfies
\begin{equation}
 \log r_K(\mathfrak a)
       \leq \lambda\log N\mathfrak a+S_g(\lambda).
 \label{an:budget}
\end{equation}
Moreover, for each prime ideal and every $\lambda>0$,
\begin{equation}
 \sum_{j\geq1}[g(q,j)-\lambda\log q]_+
       \leq\sum_{j\geq1}[v(q,j)-\lambda\log q]_+.
 \label{an:local_nonpositive}
\end{equation}
\end{lemma}

\begin{proof}
If $\mathfrak p^k$ exactly divides $\mathfrak a$, its local logarithmic
factor is $\sum_{j=1}^k g(q,j)$.  Subtracting $\lambda k\log q$ and
discarding negative increments proves \eqref{an:budget}.  For $k\geq1$,
telescoping and the logarithm series give
\[
 \sum_{j=1}^k(g(q,j)-v(q,j))
   =\log(1-q^{-k-1})+\sum_{j>k}\frac1{j q^j}\leq0,
\]
because the last sum is at most
$q^{-k-1}/((k+1)(1-q^{-1}))\leq q^{-k-1}$.
The empty prefix also has difference zero.  For a decreasing sequence,
the sum of its positive parts after subtracting a fixed price is its
maximum prefix sum.  Comparing every prefix therefore proves
\eqref{an:local_nonpositive}, including tied increments.
\end{proof}

There is also an unconditional finite covering principle.  For $h>1$,
the logarithm of the Robin bound at norm $e^h$
\[
 F_K(h)=\log c_K+\log\log h
 \quad\hbox{satisfies}\quad
 F_K''(h)=-\frac{\log h+1}{h^2(\log h)^2}<0.
\]
If a rational $\lambda>0$ and an upper enclosure $U\geq S_g(\lambda)$
satisfy $\lambda h+U<F_K(h)$ at both endpoints of an interval, concavity
proves the inequality throughout that interval.  Each support sum can
be enclosed by finitely many rational logarithm bounds; omitted primes
and exponents are excluded by $q^j\log q\geq1/\lambda$.
Closed intervals with matching endpoints consequently cover every
real logarithmic height, rather than only selected ideal norms.

\subsection{The Mertens cancellation}
\label{an:mertens}

For $t>1$, define
\begin{align*}
 \psi_K(t)&=\sum_{q^j\leq t}\log q,&
 E_K(t)&=\psi_K(t)-t,&
 A_K(t)&=\sum_{q^j\leq t}\frac1{j q^j},\\
 H_0(x)&=-\int_x^\infty\frac{E_K(t)}{t^2}\,dt,&
 w(t)&=\frac1{\log t}+\frac1{(\log t)^2},&
 H(x)&=-\int_x^\infty\frac{E_K(t)w(t)}{t^2}\,dt.
\end{align*}
The bound of \cite[Corollary 1.2]{GM} makes these improper integrals
absolutely convergent under the field RH.  Set
$\lambda_x=1/(x\log x)$ and
\[
 \mathcal D_K(x)=S_g(\lambda_x)-S_v(\lambda_x).
\]
Write $\mathcal D_q(x)$ for the difference of the two local sums in
\eqref{an:local_nonpositive} at $\lambda=\lambda_x$;
then $\mathcal D_K(x)=\sum_{\mathfrak p}\mathcal D_q(x)$.
Since $v(q,j)/\log q=1/(q^j\log(q^j))$, the positive terms in
$S_v(\lambda_x)$ correspond exactly to $q^j<x$.  Endpoint ties have
zero contribution, and hence
\begin{equation}
 S_v(\lambda_x)=A_K(x)-\lambda_x\psi_K(x).
 \label{an:Sv}
\end{equation}

The prime-ideal Mertens theorem has constant $\gamma+\log\kappa_K$;
see \cite[Theorem 1, (C1)]{GarciaLee}.  This is also the constant for
$A_K(x)$.  Indeed, if
$M_K(x)=\sum_{q\leq x}\sum_{j\geq1}1/(j q^j)$, splitting the omitted
terms at $q=\sqrt x$ and using norm multiplicity at most two gives
\[
 0\leq M_K(x)-A_K(x)
       \leq\frac4{\sqrt x}+\frac4{\sqrt x-1}
       \leq\frac{12}{\sqrt x}\qquad(x\geq4).
\]
For the first part, the tail after
$k=\lfloor\log x/\log q\rfloor$ is at most
$2q^{-k-1}<2/x$; for the second it is at most $2q^{-2}$.
Partial summation now gives the exact identity
\begin{equation}
 A_K(x)=\log c_K+\log\log x
            +\frac{E_K(x)}{x\log x}+H(x).
 \label{an:Aidentity}
\end{equation}
Substitution in \eqref{an:Sv} cancels the boundary error:
\begin{equation}
 \lambda_x x+S_v(\lambda_x)=\log c_K+\log\log x+H(x).
 \label{an:cancellation}
\end{equation}
Thus, at $x=\log N\mathfrak a$, the budget inequality becomes
\begin{equation}
 \log r_K(\mathfrak a)
 \leq\log c_K+\log\log x+H(x)+\mathcal D_K(x).
 \label{an:master}
\end{equation}
The prefix lemma permits us to discard any prime ideals outside a
chosen band when bounding $\mathcal D_K(x)$ from above.

\subsection{An integrated zero formula and field constants}
\label{an:zeros}

For signature $(0,1)$ use the completion
\[
 \Xi_K(s)=2s(s-1)
       \left(\frac{\sqrt\Delta}{2\pi}\right)^s
       \Gamma(s)\zeta_K(s),\qquad
 A_0=\log\frac{2\pi}{\sqrt\Delta}.
\]
It is entire of order one and satisfies $\Xi_K(s)=\Xi_K(1-s)$.
The Hurwitz representation and its value at zero give
$L(0,\chi_D)=1/3,1/2,1,1$ for $D=-3,-4,-7,-8$, respectively
\cite[Sections 25.11 and 25.15]{DLMF}.
Since $\Xi_K(0)=L(0,\chi_D)$ and
$\Xi_K(1)=\sqrt\Delta\,\kappa_K/\pi$, this also derives the residues
in Table~\ref{an:constants}.

Put
\begin{equation}
 B^*=2\frac{\Xi_K'(1)}{\Xi_K(1)},\qquad
 B_0=\frac{\zeta_K'(0)}{\zeta_K(0)}.
 \label{an:Bdefinitions}
\end{equation}
Logarithmic differentiation at zero and one yields
\begin{equation}
 B^*=2+2\frac{L'(1,\chi_D)}{\kappa_K}-2A_0,
 \qquad B_0=1+\gamma+A_0-\frac{B^*}{2}.
 \label{an:Bidentities}
\end{equation}
The difference of the Hadamard logarithmic derivatives at one and zero
is absolutely convergent and gives
$B^*=\sum_\rho1/\{\rho(1-\rho)\}$.
Under the field RH, writing $\rho=1/2+i\tau$, we therefore have
\begin{equation}
 B=B^*=\sum_\rho\frac1{1/4+\tau^2}\geq0.
 \label{an:zeromass}
\end{equation}
Zeros in all these sums carry their multiplicities.

\begin{lemma}[Integrated zero expansion]
\label{an:H0}
Under the field RH, for every real $x>1$,
\begin{equation}
 H_0(x)=\sum_\rho\frac{x^{\rho-1}}{\rho(1-\rho)}
       +\frac1x\left(B_0-
                  \sum_{n\geq1}\frac{x^{-n}}{n(n+1)}\right).
 \label{an:H0expansion}
\end{equation}
The zero series is absolutely convergent.
\end{lemma}

\begin{proof}
Let $P(t)=\int_0^t\psi_K(u)\,du$ and $F(t)=P(t)-t^2/2$.
The already integrated explicit formula of
\cite[Section 4, display after (4.1), (2.7), and Lemma 2.2]{GM}
specializes to
\begin{equation}
 F(t)=-\sum_\rho\frac{t^{\rho+1}}{\rho(\rho+1)}-B_0t+C
       +\log t+1-\sum_{m\geq1}\frac{t^{-m}}{m(m+1)},
 \label{an:integratedEF}
\end{equation}
where $C$ is constant.  Standard zero counting gives
$C_1=\sum_\rho|\rho(\rho+1)|^{-1}<\infty$.  Under RH the zero sum
is bounded absolutely by $C_1t^{3/2}$, so $F(T)/T^2\to0$.
Since $F'=E_K$ almost everywhere, integration by parts gives
\[
 H_0(x)=\frac{F(x)}{x^2}-2\int_x^\infty\frac{F(t)}{t^3}\,dt.
\]
The absolute sum of the weighted zero integrals is bounded by
$C_1\int_x^\infty t^{-3/2}\,dt<\infty$.
The negative-integer series has an integrable geometric majorant for
$t\geq x>1$.  These bounds justify termwise integration on the whole
unbounded interval.  The displayed operator sends the zero term to
$x^{\rho-1}/(\rho(1-\rho))$, the linear term to $B_0/x$, and $C$ to
zero.  It sends $\log t+1$ to $-1/(2x^2)$ and the $m$th remaining
term to $-x^{-m-2}/((m+1)(m+2))$.  Reindexing proves
\eqref{an:H0expansion}.  Values at the jumps of $\psi_K$ do not affect
the integrals.
\end{proof}

\begin{table}[t]
\centering
\begin{tabular}{c|c|c|r|c}
 $D$ & $\kappa_K$ & $L'(1,\chi_D)<U_D$ & $n_D$ & $B<b_D$\\
 \hline
 $-3$ & $\pi/(3\sqrt3)$ & $6/25$ & $33$ & $1/4$\\
 $-4$ & $\pi/4$ & $1/5$ & $255$ & $1/4$\\
 $-7$ & $\pi/\sqrt7$ & $1/50$ & $1024$ & $31/100$\\
 $-8$ & $\pi/(2\sqrt2)$ & $-11/500$ & $2048$ & $37/100$
\end{tabular}
\caption{Field-specific constants for the main tails.  The column
$n_D$ counts the paired blocks used for the derivative bound, except
for $D=-4$, where it counts terms of an alternating series.}
\label{an:constants}
\end{table}

Here are the finite calculations underlying Table~\ref{an:constants}.
With $f(t)=\log t/t$, the paired derivative series are
$\sum_{n\geq0}\sum_{(a,b)}[f(\Delta n+b)-f(\Delta n+a)]$,
with pairs $(1,2)$ for $D=-3$, pairs $(1,3),(2,5),(4,6)$ for $D=-7$,
and pairs $(1,5),(3,7)$ for $D=-8$.
All omitted pairs are negative since $f$ decreases past $e$.
Differentiation of the paired series is valid uniformly near $s=1$:
the derivative of
$a^{-s}-b^{-s}=s\int_a^b t^{-s-1}\,dt$, for these bounded pair lengths,
is bounded by a constant times $(1+\log n)n^{-1-\delta}$ on
$s\geq\delta>0$.  For $D=-4$, the odd partial sum of
$\sum_{n\geq1}(-1)^{n+1}\log(2n+1)/(2n+1)$ is an upper bound.
Its differentiated alternating tail converges uniformly near one.

The stated finite sums are enclosed with rational logarithms, using
\[
 \log y=2\sum_{j=0}^{m-1}\frac{z^{2j+1}}{2j+1}+R_m,
 \qquad 0\leq R_m\leq
 \frac{2z^{2m+1}}{(2m+1)(1-z^2)},\qquad z=\frac{y-1}{y+1},
\]
after reduction to $1\leq y\leq2$.
Machin's formula, alternating arctangent bounds, and
$\gamma<\sum_{j=1}^{200}1/j-\log200<29/50$ supply the other constants.
The exact inequalities used in \eqref{an:Bidentities} are
\[
\begin{array}{c|c|c|c}
 D&\hbox{residue bound}&A_0> &B^*<\\ \hline
 -3&\kappa_K>3/5&32/25&6/25\\
 -4&\kappa_K>157/200&57/50&901/3925\\
 -7&\kappa_K>59/50&431/500&4571/14750\\
 -8&\kappa_K<55/49&797/1000&917/2500
\end{array}
\]
The upper residue bound in the last row is required by the negative
derivative numerator.  These calculations also give
$797/1000<A_0<13/10$.  Together with $0\leq\gamma<29/50$ and
$0\leq B<b_D\leq37/100$, they imply $0<B_0<3$.
Consequently \eqref{an:H0expansion} gives
\begin{equation}
 |H_0(x)|\leq\frac{b_D}{\sqrt x}+\frac4x.
 \label{an:H0bound}
\end{equation}

Integration by parts, with a vanishing boundary term at infinity,
gives $H(x)=w(x)H_0(x)+\int_x^\infty w'(t)H_0(t)\,dt$.
For $t\geq x>1$,
$|w'(t)|\leq(1+2/L)/(tL^2)$.
Using \eqref{an:H0bound} and integrating $t^{-3/2}$ and $t^{-2}$
therefore proves
\begin{equation}
 |H(x)|\leq H_D^+(x):=
 \frac{b_D}{SL}\left(1+\frac3L+\frac4{L^2}\right)
 +\frac4{xL}\left(1+\frac2L+\frac2{L^2}\right).
 \label{an:Hplus}
\end{equation}
Every positive term of $H_D^+$ decreases with $x>1$.

\subsection{Prime-band loss and the infinite tails}
\label{an:tail}

Put $\theta_K(t)=\sum_{q\leq t}\log q$.
Under the field RH, \cite[Corollary 1.2, (1.5)]{GM} gives, for $t\geq100$,
\begin{equation}
 |\psi_K(t)-t|\leq\sqrt t\left(
 \frac{(\log t)^2}{4\pi}
 +\frac{\log\Delta\log t}{2\pi}+2\log\Delta+4\right).
 \label{an:GM}
\end{equation}
Norm multiplicity gives $\theta_K(y)\leq2y\log y$ for $y\geq2$.
Separating squares from higher prime powers yields
\[
 0\leq\psi_K(t)-\theta_K(t)
 \leq\sqrt t\log t+2t^{1/3}(\log t)^2.
\]
For powers $j\geq3$, use
$\theta_K(t^{1/j})\leq(2/3)t^{1/3}\log t$ and at most
$\log t/\log2$ possible exponents, using $\log2>1/2$.  Thus
\begin{equation}
\begin{aligned}
 \frac{|\theta_K(t)-t|}{t}
 &\leq\frac{(\log t)^2/12+a_D\log t+b'_D}{\sqrt t}
       +\frac{2(\log t)^2}{t^{2/3}},\\
 (a_D,b'_D)&=\begin{cases}
 (5/4,7),&D=-3,-4,\\
 (4/3,8),&D=-7,\\
 (27/20,41/5),&D=-8.
 \end{cases}
\end{aligned}
 \label{an:thetaerror}
\end{equation}
Here we used $\pi>3$ and, respectively,
$\log\Delta<3/2,2,21/10$.
All positive summands decrease once $\log t\geq4$.
At $t_0=1500000$, the bounds
$\sqrt{t_0}>1200$, $t_0^{2/3}>13000$ and
$\log t_0<29/2$ give the rational upper bounds
$254159/3744000$ for $D=-3,-4$ and $261049/3744000$ for $D=-7$.
For $D=-8$, using $\log t_0<57/4$ gives $340487/4992000$.
All are less than $7/100$.  Hence, with $\delta=7/100$,
\begin{equation}
 (1-\delta)t\leq\theta_K(t)\leq(1+\delta)t
                 \qquad(t\geq1500000).
 \label{an:relative_theta}
\end{equation}

Suppose $x\geq10^{12}$ and choose $a=3S/2$, $b=mS$, where $m=16$
or $128$.  For $a<q\leq b$ we have $q\leq x/2$ and
$q^2\log q>(9/8)x\log x$.  Both first increments are active, since
\[
 \lambda_x\log q\leq1/x\leq1/(2q)
       <1/(q+1)<\log(1+1/q),
\]
and all increments $j\geq2$ are inactive.  Thus the local difference is
\[
 \mathcal D_q(x)=\log(1+1/q)-1/q
 \leq-\frac1{2q^2}+\frac1{3q^3}\leq-\frac{k}{q^2},
\]
where we use $k=49/100$ for $m=16$ and $k=499/1000$ for $m=128$.
By Lemma~\ref{an:prefix},
\begin{equation}
 \mathcal D_K(x)\leq-k Q(a,b),\qquad
 Q(a,b)=\sum_{a<q\leq b}q^{-2}.
 \label{an:bandloss}
\end{equation}

For $f(t)=1/(t^2\log t)$ and $I=\int_a^b f(t)\,dt$,
Stieltjes integration with the endpoint convention $(a,b]$ gives
\begin{equation}
 Q(a,b)\geq(1-\delta)I-\frac{2\delta}{a\log a}.
 \label{an:stieltjes}
\end{equation}
Indeed, in $f(b)\theta_K(b)-f(a)\theta_K(a)
-\int_a^b\theta_K(t)f'(t)\,dt$, apply the lower bound
\eqref{an:relative_theta} to the positive terms and the upper bound to
the subtracted lower endpoint.
For $m=16$, one also has
$|Q-I|\leq\delta(2/(a\log a)+I)$.
Since $L>27$, $\log16<3$, and $I\leq1/(a\log a)$,
\[
 ISL\geq\frac{87}{88},\qquad
 |Q-I|SL\leq4\delta,\qquad
 \frac{49}{100}QSL\geq\frac{76391}{220000}>\frac13.
\]
For $m=128$, integration by parts in $I$ improves
\eqref{an:stieltjes} to
\[
 Q(a,b)\geq
 \frac{1-3\delta-(1-\delta)/\log a}{a\log a}
                 -\frac{1-\delta}{b\log b}.
\]
Using $\log(3/2)<41/100$ and $L>27$ therefore gives
\begin{equation}
 \frac{499}{1000}QSL\geq\frac{499}{1000}
 \left\{\left[1-3\delta-\frac{2(1-\delta)}{27}\right]
       \frac{27}{(3/2)(27/2+41/100)}
       -\frac{2(1-\delta)}{128}\right\}
 =\frac{4080740663}{8902400000}>\frac{91}{200}.
 \label{an:wideloss}
\end{equation}
The coefficient of the positive endpoint term is positive; the
substitutions use the increase of $L/(L/2+c)$ for $c>0$ and the upper
bound $L/\log b\leq2$ only in the negative term.

\begin{proposition}[Explicit main tails]
\label{an:main_tails}
Assume RH for $\zeta_K$.  Every nonzero integral ideal with
$x=\log N\mathfrak a\geq10^{12}$ satisfies
\begin{equation}
 \log r_K(\mathfrak a)
 <\log c_K+\log\log x-\frac{\mu_D}{\sqrt x\log x},
 \qquad
 \mu_{-3}=\mu_{-4}=\frac4{75},\quad
 \mu_{-7}=\frac1{10},\quad \mu_{-8}=\frac1{25}.
 \label{an:main_tail_result}
\end{equation}
\end{proposition}

\begin{proof}
In \eqref{an:Hplus}, use $L>27$ and $S\geq10^6$.
The exact upper bounds for $H_D^+(x)SL$ are
$1130573/4050000<7/25$ for $D=-3,-4$,
$4205719/12150000<7/20$ for $D=-7$, and
$5019719/12150000<83/200$ for $D=-8$.
Combine the $m=16$ loss $1/3$ with the first bound, and the $m=128$
loss with the other two, retaining $9/20$ for $D=-7$ and $91/200$
for $D=-8$.  Equation~\eqref{an:master} gives the stated strict margins.
\end{proof}

\subsection{Joining the exact finite ranges}
\label{an:joins}

For a closed interval $x\in[u,v]$, $u\geq10^6$, use the fixed prime band
\begin{equation}
 \frac32\sqrt v\leq q\leq16\sqrt u\leq\frac u2.
 \label{an:middleband}
\end{equation}
The activity argument above holds throughout the interval, including
equality at its lower band endpoint.  Consequently the rational number
\[
 \Lambda(u,v)=\sum_{3\sqrt v/2\leq q\leq16\sqrt u}
       \left(\frac1{2q^2}-\frac1{3q^3}\right)
\]
satisfies $\mathcal D_K(x)\leq-\Lambda(u,v)$ there.
Since $H_D^+$ decreases, the single strict comparison
\begin{equation}
 \Lambda(u,v)>H_D^+(u)
 \label{an:middlecheck}
\end{equation}
proves Robin's inequality on the entire interval under the field RH.
Band membership is certified by integer comparisons
$4q^2\geq9v$, $q^2\leq256u$, and $2q\leq u$; the square-root
endpoints need not be rounded numerically.

The exact middle certificates use the common mesh starting at $u=10^6$
with $v=\min(10^{12},\lceil101u/100\rceil)$ and replace $u$ by $v$
at each step.  Its $1389$ closed intervals cover $[10^6,10^{12}]$.
For each field, the prime-ideal sums use its own splitting law and
the value $b_D$ in Table~\ref{an:constants}.
In particular $2$ is inert for $D=-3$, ramified for $D=-4,-8$, and
split for $D=-7$.

The unconditional support covers of Section~\ref{an:budgets} end at
$10^6$.  Their starting heights are $13$ for $D=-4$ and $33/2$ for
the other three fields.  They overlap the exhaustive norm scans, which
end at $10^6$ and $15000000$, respectively, because
$13<\log(10^6)$ and $33/2<\log(15000000)$.
The exact endpoint comparisons use $138$ support intervals for $D=-4$,
$135$ for $D=-3,-8$, and $133$ for $D=-7$.
Thus the finite scans, unconditional support covers, conditional middle
covers, and Proposition~\ref{an:main_tails} have no gap in logarithmic
height.  Each comparison applies to every ideal in its range through
\eqref{an:budget} or \eqref{an:master}.

The rational comparisons have positive but sometimes small slack. The
following table gives downward-rounded lower bounds for the minimum endpoint
logarithmic slack of the accepted support cover and the minimum ratio of the
middle-band loss lower enclosure to the error upper enclosure.
\begin{center}\small
\begin{tabular}{rcc}
\toprule
$D$ & Support slack ($10^{-6}$ units) & Middle ratio \\
\midrule
-4 & 24 & 1.610 \\
-3 & 26 & 1.595 \\
-7 & 22 & 1.301 \\
-8 & 21 & 1.099 \\
\bottomrule
\end{tabular}
\end{center}
The first Eisenstein endpoint at $h=33/2$ has slack just above
$3.06\cdot10^{-5}$. The smallest middle ratio occurs for $D=-8$.
The first and last support cells and their exact prices are shown below.
All decimal entries in this table are terminating rational numbers.
\begin{center}\scriptsize
\begin{tabular}{rrrl}
\toprule
$D$ & Lower height & Upper height & $\lambda$ \\
\midrule
-4 & 13 & 15.045625 & 0.028892567386618734 \\
-4 & 978031.153181 & 1000000 & 0.00000007411786277193929 \\
-3 & 16.5 & 21.103458 & 0.017420396466178923 \\
-3 & 972899.127442 & 1000000 & 0.0000000745946006811553 \\
-7 & 16.5 & 28.95635 & 0.013573494794722217 \\
-7 & 975168.898407 & 1000000 & 0.00000007445579376950875 \\
-8 & 16.5 & 23.712549 & 0.02017441219520618 \\
-8 & 975600.618107 & 1000000 & 0.00000007441302076174654 \\
\bottomrule
\end{tabular}
\end{center}
The exact intervening cells and row enclosures are located by
\nolinkurl{evidence/FINITE_SOURCE_MAP.json}; the exact rational minima and
endpoint inputs are in \nolinkurl{evidence/COVER_MARGIN_SUMMARY.json}.
The finite rational endpoint test and concavity in Section~\ref{an:budgets}
apply to each support cell, and \eqref{an:middlecheck} to every middle cell.
Together the scan and these two covers bring the argument to $10^{12}$ in
logarithmic norm, from which Proposition~\ref{an:main_tails} applies.

\subsection{A sharper weighted-zero estimate}
\label{an:sharper}

The expansion \eqref{an:H0expansion} permits a sharper estimate when
the cancellation for each zero is retained before taking absolute values.

\begin{lemma}[Weighted-zero bound]
\label{an:sharpH}
Under the field RH, for every $x>1$,
\begin{equation}
 |H(x)|SL\leq B\left(1+\frac1L\right)
       +\frac4S\left(1+\frac2L+\frac2{L^2}\right).
 \label{an:sharpHbound}
\end{equation}
\end{lemma}

\begin{proof}
Write $a_\rho=1/(\rho(1-\rho))=1/|\rho|^2$.
Then $H_0(t)=\sum_\rho a_\rho t^{\rho-1}+R_0(t)$, with
$\sum_\rho a_\rho=B<\infty$ and $|R_0(t)|\leq4/t$.
The interchange in
$H=wH_0+\int_x^\infty w'H_0$
is justified by
\[
 \sum_\rho\int_x^\infty
     |w'(t)a_\rho t^{\rho-1}|\,dt
   =B\int_x^\infty|w'(t)|t^{-1/2}\,dt<\infty.
\]
For one zero, integration by parts cancels the evaluation term and gives
\[
 H_\rho(x)=\frac1\rho\int_x^\infty t^{\rho-2}w(t)\,dt.
\]
Use $w(t)=\int_0^\infty(1+u)t^{-u}\,du$.
For each fixed $\rho$, Fubini is justified by
$\int_x^\infty\int_0^\infty(1+u)t^{-3/2-u}\,du\,dt
=\int_x^\infty t^{-3/2}w(t)\,dt<\infty$.
It follows that
\[
 H_\rho(x)=\frac{x^{\rho-1}}\rho
       \int_0^\infty\frac{(1+u)x^{-u}}{1+u-\rho}\,du.
\]
On the critical line, $|1+u-\rho|\geq|\rho|$ for $u\geq0$.
Thus $|H_\rho(x)|\leq a_\rho x^{-1/2}w(x)$, and summing uses the
convergent mass $B$.  The remainder contributes at most
\[
 \frac{4w(x)}x+4\int_x^\infty\frac{|w'(t)|}{t}\,dt
 \leq\frac4{xL}\left(1+\frac2L+\frac2{L^2}\right).
\]
This proves \eqref{an:sharpHbound}; no convergence of
$\sum_\rho1/|\rho|$ is required.
\end{proof}

A corresponding refinement of the local estimate retains a possible
second $g$ increment.  For $S\leq q\leq x/2$ and $S>2$, the first
increments are active, all $v$ increments with $j\geq2$ are inactive,
and all $g$ increments with $j\geq3$ are inactive.  Indeed,
$v(q,2)\leq1/(2x)\leq\lambda_x\log q$ and
$q^3\log q\geq S^3L/2>xL$.  Therefore
\begin{equation}
 \mathcal D_q(x)\leq-\frac1{2q^2}+\frac1{3q^3}
                       +\left[q^{-2}-\frac1{2x}\right]_+.
 \label{an:two_layer}
\end{equation}
On an inner band $S<a<q\leq b<\sqrt2S$ this supplies the loss
$W(q)=1/(2x)-1/(2q^2)-1/(3q^3)$.
If $W>0$ and $W(t)/\log t$ increases on $[a,b]$, a relative theta
error $\eta$ gives the increasing-weight Stieltjes bound
\begin{equation}
 \sum_{a<q\leq b}W(q)
 \geq\frac{(1+\eta)\int_a^b W(t)\,dt-2\eta bW(b)}{\log b}.
 \label{an:innerstieltjes}
\end{equation}
This follows by applying the lower theta bound to the positive upper
endpoint and the upper bound to both subtracted terms.  Above
$\sqrt2S$ the second $g$ increment is inactive, and the decreasing-weight
estimate \eqref{an:stieltjes} applies.  The unused prime ideals have
nonpositive local differences by Lemma~\ref{an:prefix}.

\subsection{The stronger margins for discriminants \texorpdfstring{$-7$ and $-8$}{-7 and -8}}
\label{an:stronger_margins}

\begin{proof}[Proof of Proposition~\ref{prop:stronger-margins}]
Use the following common band multipliers and auxiliary constants:
\begin{equation}
\begin{aligned}
 u&=\frac{10001}{10000},\quad v=\frac{1414213}{1000000},\quad
 w_1=\frac{707107}{500000},\\
 z&=2^{20},\quad \ell=\frac{347}{1000},\quad
 k=\frac{499999}{1000000}.
\end{aligned}
 \label{an:stronger_parameters}
\end{equation}
The two bands are $(uS,vS]$ and $(w_1S,zS]$.  The field-specific
parameters are
\begin{equation}
\begin{array}{c|c|c|c|c|c}
 D&X&S_0&L_0&\eta&\overline B\\ \hline
 -7&10^{37}&3\cdot10^{18}&85&1/5000000&30143/100000\\
 -8&10^{19}&3\cdot10^9&43&1/500&917/2500
\end{array}
\label{an:stronger_table}
\end{equation}
For $x\geq X$ these satisfy $S\geq S_0$ and $L>L_0$.

First we justify the improved zero bound for $D=-7$.
Let $P_{1023}$ be the paired derivative sum through block $1023$,
and put $f(t)=\log t/t$ and $h(t)=-f'(t)=(\log t-1)/t^2$.
For $t\geq7169$, $h$ is positive and decreasing.
The three omitted integration intervals in block $n$ have total
length $7$ and lie below $7n+6$.
Their contribution to the magnitude of the negative tail is therefore
at least $7h(7n+6)$, which dominates
$\int_{7n+6}^{7n+13}h(t)\,dt$.
These consecutive intervals start at $7174$ for $n=1024$.  Hence
\[
 L'(1,\chi_{-7})\leq P_{1023}-\frac{\log7174}{7174}
 \leq U_7:=\frac{735510693983125959684070607}
                  {39614081257132168796771975168}.
\]
The last enclosure uses the rational logarithm series above.
Together with the certified inequalities
\[
 \pi>\frac{3141592653}{10^9},\qquad
 \sqrt7<\frac{2645751312}{10^9},\qquad
 A_0>\frac{864921990}{10^9},
\]
and $U_7>0$, formula~\eqref{an:Bidentities} gives
\[
 B<2+\frac{2U_7}{3141592653/2645751312}
                -\frac{1729843980}{10^9}
       <\frac{30143}{100000}.
\]
For $D=-8$ the already proved bound $B<917/2500$ suffices.

Next apply \eqref{an:thetaerror} at $t=S_0$ and use its monotonicity.
For $D=-7$, take $\log S_0<43$ and the integer lower root bounds
$\sqrt{S_0}>1732050807$, $S_0^{2/3}>2080083823051$.
For $D=-8$, take $\log S_0<22$ and lower roots $54772$ and $2080083$.
Exact substitution gives, respectively,
\[
 \frac{5553722192704715}{43233730372117557025884}
       <\frac1{5000000},\qquad
 \frac{719170409}{379767686920}<\frac1{500}.
\]
Thus $|\theta_K(t)-t|\leq\eta t$ for every $t\geq S_0$.
The logarithm bounds and adjacent integer powers certify these root
and height comparisons without numerical approximations.

The parameters in \eqref{an:stronger_parameters} satisfy
$1<u<v<\sqrt2<w_1<z$, $2z<S_0$, and
$\log v,\log w_1<\ell$.
Thus both bands lie in $[S,x/2]$ and in the domain of the theta bound.
The outer band has loss at least $kq^{-2}$ because
$1/2-1/(3S_0)>k$.
On the inner band the function
$W(t)=1/(2x)-1/(2t^2)-1/(3t^3)$ is positive: at its lower endpoint,
\[
 xW(uS)\geq\frac12-\frac1{2u^2}-\frac1{3u^3S_0}>0.
\]
Moreover $W(t)\leq1/(2x)$, $tW'(t)\geq1/(v^2x)$, and
$\log t\geq L/2$.  Since $L_0/(2v^2)>1/2$,
$W(t)/\log t$ increases, as required in \eqref{an:innerstieltjes}.
Direct integration gives
\[
 S\int_{uS}^{vS}W(t)\,dt
 \geq\frac{v-u+1/v-1/u}{2}-\frac1{6S},\qquad
 S(vS)W(vS)\leq\frac{v-1/v}{2}.
\]
Consequently the scaled inner loss, outer loss, and weighted error
are bounded by the following explicit rational expressions:
\begin{align}
 I_*={}&\frac{L_0}{L_0/2+\ell}
 \left\{(1+\eta)\left[
       \frac{v-u+1/v-1/u}{2}-\frac1{6S_0}\right]
       -\eta(v-1/v)\right\},\label{an:innerconstant}\\
 O_*={}&k\left\{\left[1-3\eta-\frac{2(1-\eta)}{L_0}\right]
       \frac{L_0}{w_1(L_0/2+\ell)}
       -\frac{2(1-\eta)}z\right\},\label{an:outerconstant}\\
 H_*={}&\overline B\left(1+\frac1{L_0}\right)
       +\frac4{S_0}\left(1+\frac2{L_0}+\frac2{L_0^2}\right).
       \label{an:sharpHconstant}
\end{align}
More precisely,
$-\mathcal D_K(x)SL\geq I_*+O_*$ and $H(x)SL<H_*$.
For $I_*$, use \eqref{an:innerstieltjes} and the positivity of its
lower bracket; for $O_*$ use the integration-by-parts bound leading
to \eqref{an:wideloss}.  The positive coefficient in $O_*$ is
strictly positive for both rows of \eqref{an:stronger_table}.
The substitutions use the increase of $L/(L/2+\ell)$ and use
$L/\log(zS)\leq2$ only in a subtracted term.
Finally \eqref{an:sharpHbound} gives $H_*$.

Substitution of the two rows gives the strict rational comparisons
\[
\begin{array}{c|c|c|c|c}
 D&I_*> &O_*> &H_*< &I_*+O_*-H_*>\\ \hline
 -7&120337/10^6&684874/10^6&304977/10^6&500234/10^6>1/2\\
 -8&1168/10^4&6593/10^4&3754/10^4&4007/10^4>2/5
\end{array}
\]
These are exact fraction comparisons. In particular, the certified
margin for $D=-7$ exceeds $1/2$ by only $234/10^6$ in the displayed
lower bound, so the sharper zero estimate and tight bound on $B_K^\ast$
are important here. Together with
\eqref{an:master}, they prove both assertions of the proposition for
every ideal in the stated logarithmic range.
\end{proof}

%% file: sections/finite_certificates.tex
\section{Exact finite certificates}\label{fin:section}

This section gives the finite part of the four sharp-cutoff arguments.
All logarithms are natural.  For a nonzero integral ideal $\mathfrak a$, write
\[
 r_K(\mathfrak a)=\frac{\sigma_K(\mathfrak a)}{N\mathfrak a},
 \qquad c_K=e^\gamma\kappa_K,
 \qquad T_K(n)=c_K\log\log n.
\]
The unit ideal is excluded from every comparison, since $\log\log 1$ is
undefined.  No zero-location assumption enters the finite computations.
The passage from these finite results to all larger ideals uses the analytic
covering arguments in Subsection~\ref{an:joins}.

\subsection{Fields, coordinates, and normalization}\label{fin:coordinates}

We use $\omega=(-1+\sqrt{-3})/2$, $\tau=(1+\sqrt{-7})/2$, and
$s=\sqrt{-2}$.  Thus $\omega^2+\omega+1=0$, $\tau^2=\tau-2$, and
$s^2=-2$.  The coordinate conventions are collected in
Table~\ref{fin:ring-table}.  A pair $(a,b)$ denotes the coefficients in the
displayed integral basis, rather than Cartesian real and imaginary parts.

\begin{table}[htbp]
\centering\small
\begin{tabular}{c c c c c}
\toprule
$D_K$ & $\mathcal O_K$ & $N(a+b\eta)$ & $|\mathcal O_K^\times|$ & $\kappa_K$\\
\midrule
$-4$ & $\mathbb Z[i]$ & $a^2+b^2$ & $4$ & $\pi/4$\\
$-3$ & $\mathbb Z[\omega]$ & $a^2-ab+b^2$ & $6$ & $\pi/(3\sqrt3)$\\
$-7$ & $\mathbb Z[\tau]$ & $a^2+ab+2b^2$ & $2$ & $\pi/\sqrt7$\\
$-8$ & $\mathbb Z[s]$ & $a^2+2b^2$ & $2$ & $\pi/(2\sqrt2)$\\
\bottomrule
\end{tabular}
\caption{Integral coordinates, unit counts, and Dedekind-zeta residues.}
\label{fin:ring-table}
\end{table}

\begin{lemma}\label{fin:principal-normalization}
The four rings in Table~\ref{fin:ring-table} are norm-Euclidean.  Their
nonzero ideals have unique generators in the following chosen regions:
\[
\begin{array}{ll}
\mathbb Z[i]:&a>0,\quad b\geq0,\\
\mathbb Z[\omega]:&a>b\geq0,\\
\mathbb Z[\tau],\ \mathbb Z[s]:&b>0,\quad\hbox{or } b=0\hbox{ and }a>0.
\end{array}
\]
Their residues are the values in Table~\ref{fin:ring-table}.
\end{lemma}

\begin{proof}
Rounding the two integral-basis coefficients gives remainder norm at most
$1/2$ in $\mathbb Z[i]$, at most $3/4$ in $\mathbb Z[\omega]$, and at most
$3/4$ in $\mathbb Z[s]$.  For $\mathbb Z[\tau]$, first round the imaginary
coordinate to a multiple of $\sqrt7/2$, then the real coordinate to the
corresponding translate of $\mathbb Z$.  The squared error is at most
$1/4+7/16=11/16<1$.  Applying these approximations to a quotient gives
Euclidean division; hence every ideal is principal.

Solving the norm-one equations gives the stated unit groups.  Multiplying
by units then gives the indicated half-open angular regions, with each
boundary included on exactly one side.  The lattice covolumes are
$1,\sqrt3/2,\sqrt7/2,\sqrt2$, respectively.  If the covolume is $v$ and the
number of units is $w$, counting lattice points in the disk of radius
$\sqrt X$ yields
\[
 \#\{\mathfrak a:N\mathfrak a\leq X\}
   =\frac{\pi}{wv}X+O(\sqrt X).
\]
The error follows, for example, by comparing fundamental cells meeting
the disk boundary with an annulus of bounded width.  Partial summation
therefore identifies the residue at $1$ as $\pi/(wv)$, giving the table.
\end{proof}

At a ramified rational prime $p$ there is one prime ideal of norm $p$;
at a split prime there are two distinct prime ideals of norm $p$; and
at an inert prime there is one prime ideal of norm $p^2$.
The exact splitting rules used by the programs are
\begin{equation}\label{fin:splitting}
\begin{array}{c|c|c|c}
D_K&\text{ramified}&\text{split}&\text{inert}\\\hline
-4&2&p\equiv1\pmod4&p\equiv3\pmod4\\
-3&3&p\equiv1\pmod3&p\equiv2\pmod3\\
-7&7&p\equiv1,2,4\pmod7&p\equiv3,5,6\pmod7\\
-8&2&p\equiv1,3\pmod8&p\equiv5,7\pmod8
\end{array}
\end{equation}
In the last row the congruences concern odd primes.  In particular, $2$
splits for $D_K=-7$ and is represented by two prime ideals of norm $2$;
it is inert for $D_K=-3$, where its prime-ideal norm is $4$.
The rules follow from the quadratic character $(D_K/p)$, or directly from
factoring the defining quadratic polynomial modulo unramified primes.

\subsection{An exact maximum at each attainable norm}\label{fin:maximum-method}

Put
\[
 A(q,a)=1+q+\cdots+q^a=\frac{q^{a+1}-1}{q-1},\qquad
 S(q,a)=\frac{A(q,a)}{q^a}.
\]
Unique prime-ideal factorization gives
$\sigma_K(\mathfrak a)=\prod_{\mathfrak p}A(N\mathfrak p,v_{\mathfrak p}(\mathfrak a))$.
For an attainable integer $n$, let
\[
 R_K(n)=\max_{N\mathfrak a=n}r_K(\mathfrak a).
\]

\begin{lemma}[Balancing the split exponents]\label{fin:balance}
Suppose $a+b=e$ and $p$ is split.  The product $S(p,a)S(p,b)$ is maximized
exactly when $|a-b|\leq1$.
\end{lemma}

\begin{proof}
Set $r=p^{-1}$.  If $b\geq a+2$, the difference between the numerators of
$S(p,a+1)S(p,b-1)$ and $S(p,a)S(p,b)$, over their common denominator
$(1-r)^2$, is
\[
 (1-r)(r^{a+1}-r^b)>0.
\]
Successive balancing proves the assertion.  For odd $e$, both ordered
balanced allocations attain the same maximum.
\end{proof}

\begin{proposition}\label{fin:norm-maximum}
Let $n=\prod p^{e_p}$.  It is an ideal norm if and only if every inert
prime has even exponent.  For an attainable $n$, the integer
$\sigma_{\max,K}(n)=nR_K(n)$ is the product of the following local factors:
\[
\begin{array}{c|c}
\text{type of }p&\text{local factor}\\\hline
\text{ramified}&A(p,e_p)\\
\text{split}&A(p,\lfloor e_p/2\rfloor)A(p,\lceil e_p/2\rceil)\\
\text{inert}&A(p^2,e_p/2).
\end{array}
\]
Thus $R_K(n)$ is an attained exact rational maximum, not merely an upper
bound.
\end{proposition}

\begin{proof}
The possible exponents follow from the three prime-ideal norm types.
The ramified and inert contributions are forced, and
Lemma~\ref{fin:balance} gives the split contribution.  Prime-ideal choices
over distinct rational primes are independent, so all local maxima can
be realized simultaneously.
\end{proof}

A least-prime-factor sieve factors every integer $2\leq n\leq L$.
Proposition~\ref{fin:norm-maximum} discards exactly the unattainable norms
and computes the maximum at each remaining norm using integer arithmetic.
When the maximum passes the desired inequality, every ideal of that norm
passes.  When the maximum fails, the program enumerates \emph{all} ordered
allocations $(a,e_p-a)$, $0\leq a\leq e_p$, at each split prime and takes
their Cartesian product.  It compares each resulting ideal separately.
This last step is necessary: the number of nonmaximizing exceptional ideals
is $2,0,16,6$ for $D_K=-4,-3,-7,-8$, respectively. An exceptional ideal
is nonmaximizing if some ideal of the same norm has strictly larger
$\sigma_K$. Conjugate split prime
ideals retain their ordered labels, while unit multiples of a generator
represent the same ideal.

\subsection{Outward transcendental enclosures}\label{fin:intervals}

Every accepting comparison uses dyadic intervals with denominator $M=2^{96}$.
A pair $(l,u)$ means the closed interval $[l/M,u/M]$.  Rational operations
round lower endpoints down and upper endpoints up; signed multiplication
uses the extrema of all four endpoint products.  This matters at $n=2$,
where $\log\log n$ is negative.

\begin{lemma}\label{fin:elementary-enclosures}
The elementary-function routines used in the finite verifiers produce
outward enclosures for $T_K(n)$ for every integer $n\geq2$.
\end{lemma}

\begin{proof}
For $1\leq y\leq2$, put $z=(y-1)/(y+1)$.  The positive logarithm series gives
\[
 \log y=2\sum_{j=0}^{m-1}\frac{z^{2j+1}}{2j+1}+E_m,
 \qquad
 0\leq E_m\leq\frac{9}{4(2m+1)3^{2m+1}}.
\]
The implementation uses $m=32$.  Exact binary range reduction writes a
positive rational as $2^k y$, and reciprocation handles arguments below
$1$.  The inner $\log n$ is positive for $n\geq2$, so a second logarithm
is valid; monotonicity transfers endpoint enclosures through this composition.

For $H_m=\sum_{j=1}^m1/j$, one has
\[
 H_m-\log m-\frac1{2m}<\gamma<H_m-\log(m+1/2).
\]
Indeed, the left-hand sequence increases to $\gamma$ by the strict
trapezoidal inequality for $1/t$, while the right-hand sequence decreases
to $\gamma$ by the strict midpoint inequality.  The programs use
$m=65536$ and enclose every harmonic summand rationally.

For $0\leq x<d+2$, positivity and a geometric bound on successive omitted
Taylor terms give
\[
 \sum_{j=0}^d\frac{x^j}{j!}\leq e^x
 \leq\sum_{j=0}^d\frac{x^j}{j!}
  +\frac{x^{d+1}}{(d+1)!}\frac1{1-x/(d+2)}.
\]
Here $d=32$.  The alternating arctangent series, with $24$ terms and the
next partial sum, encloses both terms in Machin's identity
$\pi=16\arctan(1/5)-4\arctan(1/239)$.  Integer square roots enclose the
positive square roots occurring in Table~\ref{fin:ring-table}: if
$a=\lfloor\sqrt{kM^2}\rfloor$, then $\sqrt k\in[a/M,(a+1)/M]$.
Every recurrence and final combination is rounded outward.  The positive
residue and exponential enclosures, together with signed multiplication
for $\log\log n$, therefore enclose $T_K(n)$.
\end{proof}

If $T_K(n)\in[l/M,u/M]$ and the exact integer divisor sum is $s$, the only
accepting tests are
\[
 \begin{array}{ll}
 \text{passes:}&sM<nl,\\
 \text{fails:}&sM>nu.
 \end{array}
\]
If neither holds, the verifier raises an error.  In particular equality
or an unresolved enclosure is never classified by a floating approximation.
The positive rational $(nl-sM)/(nM)$ or $(sM-nu)/(nM)$ records a lower bound
on the corresponding strict gap.  Comparison streams, including the
unattainable integers, are hashed for compact reproducibility; a replay
recomputes the arithmetic and compares the entire saved fixture as data.

\subsection{Finite results and independent ideal sums}\label{fin:results}

\begin{proposition}[Finite classification]\label{fin:finite-classification}
For each field, every ideal with $2\leq N\mathfrak a\leq L$ is classified
by the preceding exact tests.  The counts and largest exceptional norm are
those in Table~\ref{fin:certificate-table}.  The saved fixtures contain the
complete ordered prime-ideal allocations and canonical generators of all
listed exceptions.
\end{proposition}

\begin{table}[htbp]
\centering\small
\begin{tabular}{r r r r r r}
\toprule
$D_K$ & $L$ & Attainable norms & Failing norms & Failing ideals & Largest failure\\
\midrule
$-4$ & $1\,000\,000$ & $216\,340$ & $37$ & $56$ & $46\,800$\\
$-3$ & $15\,000\,000$ & $2\,455\,752$ & $37$ & $53$ & $3\,577\,392$\\
$-7$ & $15\,000\,000$ & $2\,781\,930$ & $19$ & $43$ & $7\,805\,952$\\
$-8$ & $15\,000\,000$ & $3\,361\,060$ & $23$ & $39$ & $2\,592$\\
\bottomrule
\end{tabular}
\caption{Exact finite classifications.  All counts exclude norm $1$.  The
four source revisions are R2, R3, R4, and R5, respectively.}
\label{fin:certificate-table}
\end{table}

\begin{proof}
The sieve and Proposition~\ref{fin:norm-maximum} give exhaustive norm coverage.
At every failing maximum, exhaustive ordered allocations give exhaustive
ideal coverage.  Lemma~\ref{fin:elementary-enclosures} and the two strict
integer tests certify every classification.  The accepting fixtures record
the counts in the table and a positive gap for each exceptional ideal.
For this paper, all four accepting pipelines were run anew from freshly
extracted, hash-pinned archives.  All $8+10+11+12=41$ stages passed, and each
complete extracted source tree was byte-identical after execution.
The precise paths, archive hashes, fixture hashes, and JSON data pointers
are recorded in the accompanying \nolinkurl{evidence/FINITE_SOURCE_MAP.json}.
\end{proof}

There is a second arithmetic implementation.  By
Lemma~\ref{fin:principal-normalization}, canonical lattice representatives
enumerate ideals without prime factorization.  For every ordered pair of
ideals $(\mathfrak d,\mathfrak e)$ with
$N\mathfrak d\,N\mathfrak e\leq10^6$, it adds $N\mathfrak d$ to the
accumulator for $\mathfrak d\mathfrak e$, using exact coordinate multiplication
and unit reduction.  For a fixed product, the pairs are in bijection with
its ideal divisors, so the accumulator is exactly its divisor sum.
The independently computed normwise maxima and failure sets agree with the
factorized implementation.

\begin{table}[htbp]
\centering\small
\begin{tabular}{r r r r r}
\toprule
$D_K$ & Ideals compared & Attainable norms & Failing ideals & Failing norms\\
\midrule
$-4$ & $785\,386$ & $216\,340$ & $56$ & $37$\\
$-3$ & $604\,592$ & $180\,873$ & $51$ & $35$\\
$-7$ & $1\,187\,378$ & $204\,804$ & $39$ & $16$\\
$-8$ & $1\,110\,708$ & $247\,610$ & $39$ & $23$\\
\bottomrule
\end{tabular}
\caption{Independent coordinate divisor sieves, each restricted to
$2\leq N\mathfrak a\leq10^6$.}
\label{fin:direct-table}
\end{table}

The second implementation shares the elementary-function interval kernel;
its independence concerns ideal enumeration and integer divisor sums.
For $D_K=-3,-7,-8$, every listed exceptional generator also has its divisor
sum checked directly by coordinate divisibility, including the exceptions
above $10^6$.  The direct sieve in Table~\ref{fin:direct-table} does not claim
to enumerate all ideals through $15\,000\,000$.  In particular, its smaller
exception counts for $D_K=-3$ and $-7$ must not replace the complete counts
in Table~\ref{fin:certificate-table}.

\subsection{Endpoint obstructions and the analytic joins}\label{fin:endpoints}

\begin{proposition}\label{fin:endpoint-obstructions}
Let $M_K$ be the largest failing norm in Table~\ref{fin:certificate-table}.
The principal ideals generated by the elements in Table~\ref{fin:endpoint-table}
have norm $M_K$ and satisfy $r_K(\mathfrak a)>T_K(M_K)$ unconditionally.
Consequently any theorem asserting the strict inequality for all
$N\mathfrak a>M$ must have $M\geq M_K$.
\end{proposition}

\begin{table}[htbp]
\centering\small
\begin{tabular}{r c r c c}
\toprule
$D_K$ & A generator $\alpha$ & $\sigma_K((\alpha))$ & $r_K((\alpha))$ & Gap $>$\\
\midrule
$-4$ & $180+120i$ & $156\,240$ & $217/65$ & $3/200$\\
$-3$ & $2184+1092\omega$ & $10\,536\,960$ & $4480/1521$ & $11/500$\\
$-7$ & $-1056+2112\tau$ & $45\,722\,880$ & $2835/484$ & $1/100$\\
$-8$ & $36s$ & $10\,647$ & $1183/288$ & $7/250$\\
\bottomrule
\end{tabular}
\caption{Endpoint witnesses.  ``Gap'' means
$r_K((\alpha))-e^\gamma\kappa_K\log\log M_K$; the final column contains
convenient rational lower bounds on the saved exact certificate bounds.}
\label{fin:endpoint-table}
\end{table}

\begin{proof}
The coordinate norm formulas give the stated norms.  The prime-ideal
factorizations in the fixtures give the displayed integer divisor sums
and exact ratios.  Integer cross-multiplication against the saved upper
enclosure for $T_K(M_K)$ gives the positive bounds in the final column.
The Gaussian endpoint has a second exceptional ideal, with canonical
generator $120+180i$ and the same ratio; only one witness is needed here.
An endpoint counterexample excludes every smaller proposed cutoff.
\end{proof}

The finite and analytic variables must be distinguished.  The finite scan
has upper bound $L$ on the \emph{norm}; the support certificates use
$x=\log N\mathfrak a$.  Their starting heights are
\[
 h_0=13\quad(D_K=-4),\qquad
 h_0=33/2\quad(D_K=-3,-7,-8).
\]
The exact logarithm bounds verify $13<\log(10^6)$ and
$33/2<\log(15\,000\,000)$.  The support intervals end at $x=10^6$,
the middle intervals cover $10^6\leq x\leq10^{12}$, and the main analytic
tails apply for $x\geq10^{12}$ under the respective field's Dedekind RH.
Thus the norm scan overlaps the support range, and the next two joins are
equal endpoints.  Combining the finite classifications with
Subsection~\ref{an:joins} and Proposition~\ref{an:main_tails} leaves no gap
in the range above $M_K$.  This use of the analytic tail does not change
the unconditional status of the endpoint obstructions or finite tables.

The archived R2 runner additionally repeats the original Gaussian numerical
baseline as a regression check.  Its floating calculations are not used
to justify any finite classification in this section.  The optional Claude
review scripts likewise remain historical numerical evidence; the new
four-field replay driver does not invoke them.  The exact mathematical
lemmas and the rational accepting tests specify the computational trust
boundary; the Python replays are not a proof-assistant formalization.

%% file: sections/reproducibility.tex
\section{Certificates, reproducibility, and proof status}
\label{sec:reproducibility}

\subsection{What an accepting program establishes}

The finite assertions in the preceding sections are computer-assisted.
Their programs use integer and rational arithmetic with outward
enclosures for elementary transcendental functions.
The logarithm routine reduces its argument to a fixed interval and
uses a positive atanh series with a geometric tail bound.
The enclosures for \(\pi\) and square roots are likewise derived from
explicit elementary series or integer inequalities.
No binary floating-point result decides a sign, an exception, or an
interval-coverage assertion.

Some exploratory support calculations use floating point to propose
rational prices and interval endpoints. The accepting support program
reconstructs the local events and proves all comparisons from these
rational inputs. The proposal algorithm is not a premise of the
certificate's validity.

The alternate coordinate divisor sieves supply a second implementation
of ideal arithmetic. They share elementary transcendental interval
routines with the factorization-based finite certificates; they are
therefore not independent implementations of every numerical component.
For this revision we also recomputed the divisor sum for each of the 191
listed ideals. For each divisor $d$ of its norm, we solved the integral
binary norm equation $N(\beta)=d$, tested divisibility in the ring by
multiplication by $\bar\beta/d$, and divided the count by the number of
units. A separate ball-arithmetic evaluation of the Robin bound gave a
strict failure in each case. This verifies each witness; coverage of the
remaining ideals still uses the finite certificates and analytic estimates.
The independent character check in Section~\ref{sec:classification}
similarly changes the character construction without replacing the
whole interval kernel. These common dependencies are retained in the
theorem-to-evidence map.

The Lean development proves the mathematical inequalities and
enumeration results using exact certificates, with alternative analytic
routes for some inputs to the effective arguments. The historical Python execution
and the Lean proof are distinct reproducibility routes. The proof statements
and their hypotheses are mapped in the support.

\subsection{The accompanying supplement}

The accompanying file \nolinkurl{Uncorrected_ideal_Robin_inequalities_V1_Support.zip}
contains the verification and reproducibility report, Lean sources with
file-level attribution notices, exact replay source pins, theorem and hypothesis
map, build instructions, and independent audit records. The replay preparation
step reconstructs the accepting source bytes in a local build tree and checks
every source hash. The historical computations and their
certificates are identified in the report, together with the actual scope
of the separate numerical cross-checks.

\begin{itemize}
 \item \textbf{Theorem and hypothesis map.} See
 \texttt{lean/THEOREM\_AND\_HYPOTHESIS\_MAP.md} inside the support archive.
 \item \textbf{Lean rebuild instructions.} See
 \texttt{lean/REBUILD.md} inside the same archive.
 \item \textbf{Verification and Reproducibility Report.} See
 \nolinkurl{Verification_and_Reproducibility_Report.md}.
\end{itemize}

The source proof uses Lean 4.19.0 and pinned Mathlib dependencies. Codex rebuilt all
project modules and the separate importing audits from a clean project
object directory on Windows, using external library objects from pinned
checkouts. The replay checks the compiler and source hashes and dependency
revision identifiers, but the pre-existing external library objects are a
trusted prerequisite. Their contents were not independently rebuilt or
authenticated by this project. The separate receipt reconciliation and
original source plan are supplied.
The paper's LaTeX sources and bibliography are also included.

\subsection{Assurance, review, and remaining questions}

The author uses his own published research and verification protocol,
the \emph{AI Assisted Mathematical Research Public Release Standard}
(AIM-R), version 2.6, editorial edition 2 \cite{AIMR26}.
The writing follows his organization and readability guide \cite{ReadabilityGuide}.
The operative protocol is AIM-R v2.6, adopted 22 October 2026.
The formal verification covers the printed mathematical conclusions,
including Theorem~\ref{thm:classification}, Corollary~\ref{cor:robin-classification},
Theorem~\ref{thm:cutoffs}, Proposition~\ref{prop:stronger-margins},
and the exact finite counts and bounds. The claim map also records the
separately proved analytic lemmas. The paper uses Greni\'e--Molteni (1.5)
in (4.15) and Garcia--Lee for the written analytic route. The formal route
constructs the integrated explicit formula and weighted Mertens identity,
and derives its own prime-error estimate and finite band bounds.
The general Greni\'e--Molteni estimate in (4.15) has no constructed Lean
proof in this project. The formal proofs of the field conclusions do not
depend on that estimate or on Whidden's sharp-limsup theorem as assumptions.
The conditional results retain precisely their stated hypotheses.
The transitive axiom audit found only \texttt{propext},
\texttt{Classical.choice}, and \texttt{Quot.sound}.
The proof assistant's kernel and pinned mathematics libraries form the
formal verification environment. The original source receipts are pinned
to Revision 3. The support includes the exact predecessor PDFs and source
comparison, and binds this edition's unchanged theorem claims to those
same verified source inputs. The distributed notice-bearing files are
bound to those inputs by an exact reversible comment-only comparison; the
historical accepting plan and receipts retain their original hashes.
No qualified human mathematical examination is recorded.

Claude examined the four forward proofs and both stronger margins in
private Revision 2 on 30 November 2026, reconstructing the analytic argument and checking
constants and finite ranges. On 23 December 2026 a fresh Claude session
reviewed Revision 4 (CR4F01), including the classification, both directions
of the criteria, the stronger margins, the finite census and the exposition.
It found no mathematical error, reproduced every numerical claim it tested,
and recommended evidence and presentation corrections addressed in this edition.
Its numerical controls of the coverage mesh were floating-point checks.
It received 3328 of the 3919 base Lean modules and inspected definitions,
audit roots and receipts,
with 591 generated witnesses omitted for transport size, and compiled no Lean.
A fresh GPT-6.2 session reviewed the first Version 1 candidate (BZ01),
replayed the exact discriminant classification, Gaussian finite comparison,
all four support and middle covers, and both stronger tail certificates.
Independent census and coordinate-divisor checks corroborated the finite results.
It found no mathematical defect and raised assurance, dependency-cache,
redistribution and navigation issues addressed in this edition. It inspected
formal declarations and receipts but did not compile Lean.
Claude is from an AI model family that also contributed to the development.
GPT and Claude developed formal proof components. Codex integrated those
proofs and performed the clean development build and separate importing
axiom audits. No outside reviewer has completed a full-project source rebuild. The
scope of this review is documented in the verification report; its full return and disposition are retained in the research archive.

Theorem~\ref{thm:classification} classifies all quadratic fields by
the sign of \(C_K^\ast\). Theorem~\ref{thm:cutoffs} determines numerical
cutoffs for four fields only. Among the eligible imaginary fields,
the discriminants \(-11,-15,-20,-23\) remain without sharp numerical
cutoffs in this project. The twelve real fields also remain open
as effective cutoff problems here. The small negative coefficient
at \(D=57\) makes it a particularly sensitive test of a future
effective treatment.

Further quantitative improvements to the tails may reduce the
heights at which stronger margins hold. They do not affect the
endpoint obstructions establishing the four sharp norm cutoffs.
The thresholds in Proposition~\ref{prop:stronger-margins}
are explicit sufficient values.

\subsection*{Acknowledgments and preparation}

The preliminary Gaussian review and its twenty-field numerical
candidate list were supplied from a Claude-assisted investigation.
The present research development, exact computations, exposition,
and internal checks used ChatGPT, Codex and Claude under the
author's direction. The author directs the investigation and is responsible for the paper.

\subsection*{Comments and Corrections}

The author welcomes comments, questions and suggested corrections at
\url{https://tally.so/r/XxVr7O}. Please identify the edition and statement or page. Substantive corrections
will be linked to the preserved affected version under AIM-R \cite{AIMR26}.

%% file: sections/coefficient_table.tex
\section{The twenty negative coefficients}\label{app:coefficients}
Table~\ref{tab:coefficient-intervals} gives decimal enclosures obtained by
outward integer rounding of the exact dyadic certificates.
The threshold \(2\sqrt2-2\) lies in \([0.828427,0.828428]\).
The last column is a rounded-down positive lower bound on the
separation from that threshold. These displayed decimals are not
acceptance inputs. The complete table of all \(156\) fields, including
the positive cases, is included in the computational supplement. Among the
156 fields, the two closest positive cases are $D=-24$ and $D=73$. Exact
outward enclosures for $C_K^*$ in these cases are $[0.01481,0.01482]$
and $[0.01510,0.01512]$, respectively.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(D\)&Series endpoint \(N\)&\(B_K^\ast\) lower&\(B_K^\ast\) upper&Separation\hspace{0pt}\\
\midrule
-3 & 16386 & 0.159421 & 0.159422 & 0.669005 \\
-4 & 16384 & 0.201759 & 0.201760 & 0.626667 \\
-7 & 16387 & 0.301427 & 0.301428 & 0.526999 \\
-8 & 16384 & 0.362264 & 0.362265 & 0.466162 \\
-11 & 16390 & 0.553704 & 0.553705 & 0.274722 \\
-15 & 16395 & 0.505556 & 0.505557 & 0.322870 \\
-20 & 16400 & 0.684949 & 0.684950 & 0.143477 \\
-23 & 16399 & 0.615497 & 0.615499 & 0.212928 \\
\midrule
5 & 16385 & 0.202748 & 0.202749 & 0.625678 \\
8 & 16384 & 0.281622 & 0.281624 & 0.546803 \\
12 & 16392 & 0.376357 & 0.376359 & 0.452068 \\
13 & 16393 & 0.442843 & 0.442845 & 0.385582 \\
17 & 16388 & 0.433347 & 0.433349 & 0.395078 \\
21 & 16401 & 0.660418 & 0.660421 & 0.168006 \\
24 & 16392 & 0.598394 & 0.598397 & 0.230030 \\
28 & 16408 & 0.618936 & 0.618939 & 0.209488 \\
33 & 16401 & 0.612605 & 0.612608 & 0.215819 \\
40 & 16400 & 0.743680 & 0.743684 & 0.084743 \\
41 & 16400 & 0.728961 & 0.728965 & 0.099462 \\
57 & 16416 & 0.814776 & 0.814781 & 0.013647 \\
\bottomrule
\end{tabular}
\caption{Certified outward decimal intervals for the twenty fields
with negative \(C_K^\ast\).}\label{tab:coefficient-intervals}
\end{table}

%% file: references.bib
@article{Robin,
  author = {Robin, Guy},
  title = {Grandes valeurs de la fonction somme des diviseurs et hypoth\`ese de {Riemann}},
  journal = {Journal de Math\'ematiques Pures et Appliqu\'ees},
  volume = {63},
  number = {2},
  year = {1984},
  pages = {187--213}
}

@misc{Whidden,
  author = {Whidden, Jonas},
  title = {{Robin}-Type Criteria for {Dirichlet}, {Dedekind}, and Automorphic {Riemann} Hypotheses with Formal Proofs in {Lean}},
  year = {2026},
  howpublished = {Hexagon manuscript, public record 2611.01174v1, \url{https://hexagonmath.org/2611.01174v1}},
  url = {https://hexagonmath.org/2611.01174v1},
  note = {Public record dated 28 November 2026. The inspected PDF is internally labelled v2; its exact identity is recorded in the source register. Theorem 4.2 and equation (4.12) are manuscript results outside the source's stated Lean-checked scope}
}

@article{Defant2014,
  author = {Defant, Colin},
  title = {Multiperfect Numbers in Certain Quadratic Rings},
  journal = {International Journal of Mathematics and Computer Science},
  volume = {9},
  number = {2},
  year = {2014},
  pages = {49--61},
  url = {https://future-in-tech.net/9.2/R-MultiperfectDefant.pdf}
}

@article{Defant2017,
  author = {Defant, Colin},
  title = {On 2-powerfully perfect numbers in three quadratic rings},
  journal = {Notes on Number Theory and Discrete Mathematics},
  volume = {23},
  number = {2},
  year = {2017},
  pages = {1--11},
  url = {https://nntdm.net/papers/nntdm-23/NNTDM-23-2-001-011.pdf}
}

@article{GM,
  author = {Greni\'e, Lo{\"i}c and Molteni, Giuseppe},
  title = {Explicit versions of the prime ideal theorem for {Dedekind} zeta functions under {GRH}},
  journal = {Mathematics of Computation},
  volume = {85},
  year = {2016},
  pages = {889--906},
  doi = {10.1090/mcom3031},
  eprint = {1312.4463},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1312.4463v4},
  note = {The inspected preprint is arXiv:1312.4463v4, 17 September 2015}
}

@misc{GarciaLee,
  author = {Garcia, Stephan Ramon and Lee, Ethan Simpson},
  title = {Unconditional Explicit {Mertens}' Theorems for Number Fields and {Dedekind} Zeta Residue Bounds},
  year = {2021},
  eprint = {2007.10313},
  archivePrefix = {arXiv},
  howpublished = {\url{https://arxiv.org/abs/2007.10313v4}},
  url = {https://arxiv.org/abs/2007.10313v4},
  note = {Version 4, 12 March 2021; Theorem 1, assertion (C1)}
}

@misc{DLMF,
  author = {{National Institute of Standards and Technology}},
  title = {{NIST} Digital Library of Mathematical Functions},
  howpublished = {\url{https://dlmf.nist.gov/}},
  url = {https://dlmf.nist.gov/},
  note = {Sections 5.4--5.5, 25.2, 25.4, 25.11, 25.15, and 27.9; accessed 29 November 2026}
}

@misc{Conrad,
  author = {Conrad, Keith},
  title = {Factoring in Quadratic Fields},
  howpublished = {\url{https://kconrad.math.uconn.edu/blurbs/gradnumthy/quadraticgrad.pdf}},
  url = {https://kconrad.math.uconn.edu/blurbs/gradnumthy/quadraticgrad.pdf},
  note = {Undated expository notes, Theorem 3.4; accessed 29 November 2026}
}

@article{HausmanShapiro,
  author = {Hausman, Miriam and Shapiro, Harold N.},
  title = {Perfect ideals over the {Gaussian} integers},
  journal = {Communications on Pure and Applied Mathematics},
  volume = {29},
  number = {3},
  year = {1976},
  pages = {323--341},
  doi = {10.1002/cpa.3160290306},
  url = {https://onlinelibrary.wiley.com/doi/10.1002/cpa.3160290306},
  note = {Publisher metadata checked; the full article was not accessible in the present source review}
}

@incollection{Ihara,
  author = {Ihara, Yasutaka},
  title = {On the {Euler--Kronecker} constants of global fields and primes with small norms},
  booktitle = {Algebraic Geometry and Number Theory},
  editor = {Ginzburg, V.},
  series = {Progress in Mathematics},
  volume = {253},
  publisher = {Birkh{\"a}user},
  year = {2006},
  pages = {407--451},
  doi = {10.1007/978-0-8176-4532-8_5},
  url = {https://www.kurims.kyoto-u.ac.jp/~kenkyubu/emeritus/ihara/Publications-and-Recent-Preprints/RecentArticles/pdf-files/1A.pdf}
}

@article{LagariasLi,
  author = {Lagarias, Jeffrey C.},
  title = {{Li} coefficients for automorphic {$L$}-functions},
  journal = {Annales de l'Institut Fourier},
  volume = {57},
  number = {5},
  year = {2007},
  pages = {1689--1740},
  doi = {10.5802/aif.2311},
  url = {https://www.numdam.org/articles/10.5802/aif.2311/}
}

@article{Lamzouri,
  author = {Lamzouri, Youness},
  title = {The distribution of {Euler--Kronecker} constants of quadratic fields},
  journal = {Journal of Mathematical Analysis and Applications},
  volume = {432},
  number = {2},
  year = {2015},
  pages = {632--653},
  doi = {10.1016/j.jmaa.2015.06.065},
  eprint = {1410.1603},
  archivePrefix = {arXiv},
  url = {https://arxiv.org/abs/1410.1603},
  note = {The inspected full text is arXiv:1410.1603v1, 7 October 2014}
}

@misc{NumberDBEK,
  author = {{NumberDB contributors}},
  title = {{Euler--Kronecker} constants of quadratic fields ({T230})},
  howpublished = {\url{https://numberdb.org/T230}},
  url = {https://numberdb.org/T230},
  note = {Finite computational table; accessed 29 November 2026}
}

@misc{NumberDB, author={{NumberDB}}, title={Li coefficients for quadratic {Dirichlet} {$L$}-functions, {Table T718}}, howpublished={\url{https://numberdb.org/T718}}, note={Accessed 29 November 2026}}

@misc{AIMR26,
  author = {Barritz, Robert},
  title = {{AI Assisted Mathematical Research Public Release Standard}},
  year = {2026},
  note = {Version 2.6, editorial edition 2},
  howpublished = {\url{https://doi.org/10.5281/zenodo.23844700}}
}

@misc{ReadabilityGuide,
  author = {Barritz, Robert},
  title = {Organization and readability of mathematical papers prepared with AI},
  year = {2026},
  note = {Version 1},
  howpublished = {\url{https://doi.org/10.5281/zenodo.23844043}}
}

@article{Badzyan,
  author = {Badzyan, A. I.},
  title = {The {Euler--Kronecker} constant},
  journal = {Mathematical Notes},
  volume = {87}, number = {1}, pages = {31--42}, year = {2010},
  url = {https://www.mathnet.ru/eng/mzm4736}
}

@article{MourtadaMurty,
 author={Mourtada, Mariam and Murty, V. Kumar},
 title={Distribution of values of {$L'/L(\sigma,\chi_D)$}},
 journal={Moscow Mathematical Journal}, volume={15}, number={3},
 pages={497--509}, year={2015}, doi={10.17323/1609-4514-2015-15-3-497-509},
 url={https://www.mathjournals.org/mmj/2015-015-003/2015-015-003-005.html}
}
